\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\F}{\mathcal F}
\newcommand{\pos}[1]{(#1)_+}

\newcommand{\eps}{\varepsilon}

\usepackage[hidelinks,bookmarks=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The value of observing spectra before allocating rank},
pdfauthor={Hu Junkai},pdfsubject={Sharp dimension bounds and the exact odd-rank defect}}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\allowdisplaybreaks[2]
\title{The value of observing spectra before allocating rank\\[5pt]
\large Sharp dimension bounds and the exact odd-rank defect}
\author{Hu Junkai}
\date{Preprint, December 2026}
\begin{document}
\maketitle
\begin{abstract}
An integer rank budget is shared among blocks of nonincreasing
nonnegative spectra. Each block has fixed mass and at most $d=n+2$
coordinates, with $n\ge1$. Every combination of admissible spectra
is feasible. We compare the worst-case sum captured by a fixed
allocation of prefix lengths with the guarantee obtained when the
allocation can depend on the observed spectra. For total mass one,
the largest possible gain is $C=n/(5n+3)$ at every positive even
rank and is strictly smaller at every odd rank. We characterize
equality at even ranks. With unrestricted total mass, the minimum
defect at unit price is $C(n^2+1)/(n^2+n+1)$ for every odd rank
$2m+1\ge3$. Consequently, for fixed $d$, the normalized odd-rank
shortfall is $\gamma_d/m+O_d(m^{-2})$, where
$\gamma_d=n(n+1)(n^2+1)/[(5n+3)^2(n^2+n+1)]$.
The analytic proof combines adjacent prefix minimizers with an
integer count of the last occupied position and a comparison of
tail contributions at several thresholds.
\end{abstract}

\section*{Introduction}
Suppose a truncation budget is shared between several spectra. A fixed
allocation has to protect against a different worst spectrum for each
prefix length. After observation, one simply takes the largest entries
across the blocks. The question is how much the incompatibility of the
prefix minimizers can cost.

Consider a block offering $(3,3,0)$ or $(4,1,1)$ and a fixed singleton
of mass two. With two slots the best guaranteed fixed sum is five,
whether both slots go to the variable block or one is reserved.
After observation the first row calls for both slots, and the second
calls for one slot and the singleton. Both choices give six. The gain
after normalization is $1/8$, already the largest possible for blocks
of length three.

The proof uses two familiar constructions. The minimum prefix curve
is the Lorenz curve of the majorization infimum. See \cite{bosyk} for
the lattice perspective. Liu, Yang and Qiao \cite[Lemma 2]{liu}
also describe the infimum via one attaining row per prefix. Their
measurement outcomes are linked by one state. Here the choice set
is rectangular. If $h_s$ consists of the increments of the lower prefix
curve in block $s$, the fixed value is the top-$k$ sum of $\bigoplus_s h_s$.
The adaptive value is the $k$th prefix of the majorization infimum of
all sorted joint concatenations. We quantify the difference.
The direct-sum bounds in \cite[Theorems 1 and 2]{stevins} concern
two given distributions and their meet and join. Threshold optimization for sums of the largest
entries is studied in \cite{ot}. We compare two orders of decision
under a product uncertainty set. Independence here means that every
combination of admissible rows is feasible. There is no probability law
on the spectra. In particular a physical model imposing additional
cross-block constraints would require a separate justification.

For an illustration of the independence assumption, let two blocks
both offer $(2,0,0)$ and $(1,1,0)$. At rank three, the minimum
observed top sum is three. If the rows must differ, the minimum
becomes four while the individual prefix minima stay the same.

\paragraph{Relation to robust allocation.}
After negating the payoffs, the difference of the two guarantees is
the robust value of perfect information in the sense of
\cite{mdp}. The static problem is related to the separable robust
allocation model of \cite{chen}. In our case each payoff curve is a
discrete concave prefix sum with prescribed endpoints.

Sadahiro \cite{sadahiro} compares fixed sensor coordinates with
coordinates chosen after a prediction horizon is announced. The gain
includes an explicit odd-budget term. With one harmonic mode of
weight one and budget one, a fixed coordinate can capture zero at
some horizon, whereas the better of the two always captures at least
one half. In our formulation both decisions select a prefix of length
one and give the same guarantee. More generally, if we allow all
combinations of the individual two-entry spectra in that model, the
balanced pair in each block simultaneously minimizes both prefixes.
The observation advantage then vanishes.

\paragraph{Main result.}
Write $F_i$ for a prefix sum, including $F_0=0$. Set $C=n/(5n+3)$
for $n=d-2\ge1$. Temporarily allow
arbitrary total mass and put $a_s=\max_i(\min_X F_i(X)-i)$ in
block $s$ of mass $w_s$. Let $B_k$ be the minimum sum of the $k$
largest entries after concatenation. Define
\[
 b_m(d)=\inf\left\{k+\sum_s(a_s+Cw_s)-B_k\right\},\qquad k=2m+1 .
\]
The infimum ranges over finite products of nonempty compact families,
with a common mass within each family and zero padding when needed.
We prove
\[
 \boxed{\displaystyle b_0(d)=C,\qquad b_m(d)=
 \frac{n(n^2+1)}{(5n+3)(n^2+n+1)}\quad(m\ge1).}
\]
For total mass one, let $\Delta_k(d)$ denote the maximum advantage
of observing the spectra. For fixed $d\ge3$ the formula implies
\[
 C-\Delta_{2m+1}(d)=
 \frac{n(n+1)(n^2+1)}{(5n+3)^2(n^2+n+1)}\,\frac1m
 +O_d(m^{-2}).
\]
The exact assertion concerns a fixed price and unrestricted mass.
The asymptotic assertion optimizes the price under mass normalization.

\paragraph{What is lost by maximizing over ranks.}
Let $P$ be the sorted concatenation of the blockwise majorization
infima and $Q$ the majorization infimum of the sorted concatenations.
Write $A_j$ for the optimal fixed guarantee. Then $A_j=F_j(P)$ and
$B_j=F_j(Q)$. For total mass one, the maximum over $j$ of $B_j-A_j$
is the total variation distance from $Q$ to the distributions
majorized by $P$ \cite[Proposition 5]{hos}. The threshold identities
in \cite[Section 2]{blanchi} express this maximum as
$\sup_{u\ge0}(E_Q(u)-E_P(u))$, where $E_X(u)=\sum_i(X_i-u)_+$.
For a prescribed rank and arbitrary total mass $W$, the defect
inside the infimum defining $b_m$ can instead be written as
\[
 CW-\bigl(E_Q(1)-E_P(1)\bigr)+\bigl(k+E_Q(1)-F_k(Q)\bigr).
\]
Indeed $E_P(1)=\sum_s a_s$ by the prefix representation in Section 2.
The last term is nonnegative. It vanishes precisely when $k$ lies
between the number of entries of $Q$ strictly above one and the
number at least one. Keeping this integer condition is essential.

\paragraph{Why the odd correction is constant at unit price.}
The extremal construction at even rank consists of repeated pairs
of slots. At odd rank one can start with three slots and add pairs
of slots without increasing the defect. The difficulty is the reverse
inequality. A block can make a negative contribution to an otherwise
useful common price bound. To control this possibility, we compare
two realizations of the entire instance. One is evaluated at a high
price, and in the other we keep track of the last selected entry.
Groups of even size leave either one partially occupied group or
a discrepancy of at least one. The compensation estimate shows
that any deficit at a fine tail forces sufficient contributions
elsewhere to pay for that last entry.

\paragraph{Values in the intermediate dimensions.}
Here are the exact defects and the sharp lower endpoints used
after the two common price tests. The coordinate cap is $d=n+2$.
\[
\begin{array}{c|ccc}
d&6&7&8\\\hline
b_m(d),\ m\ge1&68/483&65/434&74/473\\
x_0&195/659&63/233&35/139
\end{array}
\]
The lower endpoints are sharp for the price rule in Section~\ref{sec:middle}.
Its admissible interval becomes empty at dimension nine.

\paragraph{Organization.}
Sections 1--11 establish the dimension bound and its equality cases.
Sections 12--15 transfer the fixed-price problem to the asymptotic
one by a stability estimate. Sections 16--19 give the common
construction and the lower bound in dimensions three through five.
The remaining sections prove the lower bound in every higher dimension.
Readers interested only in the exact defect can start with (S1)
and proceed directly to Section 16.

\clearpage
{\small\tableofcontents}
\clearpage
\section{The allocation problem and the dimension bound}
There are finitely many blocks. Each $\F_s$ is a nonempty family of nonincreasing nonnegative real vectors of length $d_s\le d$, with common sum $W_s$ within each block and $\sum_s W_s=1$. Write $F_i(x)=\sum_{h=1}^i x_h$ and $m_s(i)=\inf_{\F_s} F_i$, including $F_0=0$. At feasible integer rank $k$, allocations are integer vectors $0\le j_s\le d_s$ with $\sum_s j_s=k$. Define
\[
 A_k=\max_j\sum_s m_s(j_s),\qquad
 B_k=\inf_{x\in\prod_s\F_s}\max_j\sum_s F_{j_s}(x_s).
\]
Let $\Delta_k(d)$ be the supremum of $B_k-A_k$ over all such instances. Closure preserves both values by continuity and makes each family compact. We henceforth take closures and pad to length $d$ with zeros. Padding preserves both optima since unused slots can always be reassigned to actual entries without decreasing a sum.
\begin{theorem}
For every integer $d=n+2\ge2$ and every feasible rank,
\[
 0\le B_k-A_k\le C_d=\frac{n}{5n+3}.
\]
For $m\ge1$ and $e\in\{0,1\}$,
\[
 \frac{mn}{m(5n+3)+e(n+1)}\le\Delta_{2m+e}(d)\le C_d.
\]
In particular $\Delta_{2m}(d)=C_d$ and $\lim_{k\to\infty}\Delta_k(d)=C_d$. At rank one the gap is zero by independent minimization of the first entries.
\end{theorem}

\paragraph{The exchange at rank two.}
For $d\ge3$ put $t=(d-2)/(d-1)$.

Write $W=1$ for total mass. It suffices to consider $A=A_2$, $\delta=B_2-A>0$. Choose a first-prefix minimizer in
each block. No split between two blocks can exceed $A$ in this
realization. Thus some block has a row $P$ with $F_2(P)\ge A+\delta$.
Let $x=P_1$ and let $y$ be the largest minimum first entry in the
other blocks, or zero after adding a zero block. Since $A\ge x+y$,
$P_2\ge y+\delta$. The selected block has mass $w\ge2(y+\delta)$.
In particular $x>y$.

Replace only $P$ by a second-prefix minimizer $Q$ of this block.
Now $F_2(Q)\le A$ and any two entries outside this block sum to at
most $2y\le A$. Hence $Q_1+y\ge A+\delta$ and $Q_2\le y-\delta$.
Combining the two mass bounds gives
\[
 A+\delta\le w\le A+(d-2)(y-\delta),
 \qquad \delta\le t y .
\]
Finally $W\ge w+y\ge3y+2\delta$, whence
$\delta/W\le t/(3+2t)=C_d$. 
The construction in Section 5 attains this value.
At larger ranks an optimal allocation may take multiple entries from
several blocks. We replace the outside value $y$ by a common
threshold. Within each block the last prefix whose witness reaches
that threshold and the next prefix play the roles of $P$ and $Q$.
Averaging three thresholds cancels the global rank term.

\section{Reduction to one block}
Suppress the block index and set
\[
 a(u)=\max_i(m(i)-iu),\quad E_x(v)=\sum_i\pos{x_i-v},
 \qquad G(v)=\min_{x\in\F}E_x(v).
\]
Here $z_+=\max(z,0)$. The curve $m$ is increasing in the weak sense and discretely concave by taking infima in the midpoint inequality. Its successive increments are thus decreasing. By the discrete greedy principle (see \cite{greedy}), taking the largest $k$ increments across blocks, breaking ties in prefix order, gives
\[
 A_k=\min_{u\ge0}\left(ku+\sum_s a_s(u)\right).
\]
Indeed $a_s$ sums positive excesses of the increments and the $k$th largest increment is a minimizing threshold (use the largest for $k=0$). For every $v\ge0$, independence gives $B_k\le kv+\sum_s G_s(v)$ by choosing a minimizing spectrum in each block. Thus the following lemma, averaged at a minimizing $u$, gives the upper bound. The lower bound zero follows from weak minimax.
\begin{lemma}
There is a distribution of $v$ with mean $u$, depending only on $u,d$, such that
$\mathbb E G(v)\le a(u)+C_d W$ for every block of mass $W$.
\end{lemma}
Padding to $d$ preserves both functions. At $u=0$ take $v=0$. For $d=2$ the first prefix minimizer minimizes both prefixes, so $G(u)=a(u)$. Below we scale every entry and price together.

\subsection{Three coordinates}
Normalize $u=3$ and write $a=a(3)$. Use prices $2,3,4$ in proportions $3,2,3$. We need
\[
 3L+2M+3H\le8a+W,\qquad (L,M,H)=(G(2),G(3),G(4)).
\]
Choose $P,Q$ minimizing the first and second prefixes respectively.
Thus $P_1\le3+a$, $Q_1+Q_2\le6+a$ and $W\le9+a$.
If $W\le6+a$, every prefix of $P$ gives $E_P(3)\le a$.
Hence $H\le M\le a$ and
\[
 L\le W/3+2a/3
\]
by $(x-2)_+\le x/3+2(x-3)_+/3$. This proves the claim with
slack at least $a$. Equality requires $a=0$ and $P$ made up of
zeros and threes, with $L=W/3$ and $M=H=0$.

Otherwise put $b=W-6-a\in(0,3]$, $z=\min(a,b)$ and
$(l,m,h)=(L-a,M-a,H-a)$. We need
\[
 3l+2m+3h\le6+a+b.
\]
Since $Q_3\ge b$, $Q_1\le W-2b=6+a-b$.
At price $v$ the excess is the maximum over prefixes of
$F_i-iv$. For $P$ use $F_1\le3+a$, $F_2\le6+a+z$ and for
$Q$ use the two caps above. Taking the full prefix into account gives
\[
\begin{array}{c|ccc}
 &l&m&h\\ \hline
 P&\max(2+z,b)&z&\max(-a,-1,z-2)\\
 Q&\max(4-b,b)&3-b&\max(-a,2-b)
\end{array}
\]
where each entry is an upper bound.
If $b\ge2$, the second row gives $3l+2m+3h\le 6+b$.
Equality requires $a=0$ and $M=3-b$.
Since then $P_1\le3$, we have $M=0$, hence $b=3$ and $P=(3,3,3)$.

For $b<2$ we have $l\le\min(2+z,4-b)$ and $m\le z$.
We distinguish three branches of the first-row bound on $h$.
\begin{itemize}
\item If $a\le1$, then $h\le-a$ and
$3l+2m+3h\le6+5z-3a\le6+a+b$.
\item If $a>1$ and $z<1$, then $h\le-1$ and
$3l+2m+3h\le3+5z<6+a+b$, since $a+b\ge2z$.
\item If $a>1$ and $z\ge1$, then $h\le z-2$ and
$3l+2m+3h\le6-3b+5z\le6+a+b$.
\end{itemize}
Equality in either non-strict branch requires $a=b=z$ and $m=z$.
Since $M=2a>0$, the first prefix of $P$ cannot realize that much
excess at price three, and the full prefix gives $2a-3$.
Thus the first two entries carry the full mass and
$P=(3+a,3+a,0)$. For $a<1$ we get $L=2+2a,H=0$.
For $a\ge1$ we have $a\le3/2$ by $m\le3-b$, and
$L=4,H=2a-2$. At price two the second and full prefixes of $Q$
give strictly less than four, so $Q_1=6$ and $Q=(6,a,a)$.

\section{Two adjacent witnesses in dimension four and above}
Normalize $u=1$. Put
\[
 r=\frac{n}{2(n+1)}\in[1/3,1/2),\quad \beta=2r-1/2,\quad
 (L,M,H)=(G(1-r),G(1),G(1+r)).
\]
Use weights $1,\beta,1$ divided by $2+\beta$. As $r/(2+\beta)=C_d$, we need
\[
 L+\beta M+H\le(2+\beta)a(1)+rW.
\]
Choose a minimizing row for each prefix $i=1,\ldots,d$. Let $j$ be the last index whose own row has entry $i$ at least one, or zero if none. If $j=0$, the first row gives $M=H=0,L\le rW$. If $j=d$, the last row gives $L\le a(1)+rd$, $M,H\le a(1)$ and $W\ge d$.

Otherwise take the rows $P,Q$ for $j,j+1$. Set
\[
 q=1/j,\quad a=\min\{a(1)/j,W/j-1\},\quad b=W/j-1-a,
 \quad p=P_j-1,\quad s=1-Q_{j+1}.
\]
Then $0\le p\le a$, $b\ge0$, $0\le s\le1$, and
$F_j(P)/j\le1+a$, $F_{j+1}(Q)/j\le1+a+q$.
Write $(l,m,h)=(L,M,H)/j-(a,a,a)$. It suffices to show
\[
 D=l+\beta m+h-r(1+a+b)\le0.
\]
The first $j$ entries of $P$ each lose at least the smaller of the price and $1+p$ under clipping. The remaining mass is at least $jb$ and each remaining entry is at most $1+p$, so it loses at least the fraction $\min(1,t/(1+p))$ at price $t$. Hence
\[
 l\le r+b\frac{p+r}{1+p},\quad m\le b\frac p{1+p},\quad
 h\le\begin{cases}-p&p\le r,\\-r+b(p-r)/(1+p)&p\ge r.\end{cases} \tag{P}
\]
The tail of $Q$ gives $b\le q+((n+1)q-1)(1-s)$. At price $t\ge1-s$ only the first $j+1$ can contribute. If the excess is positive, the first entry loses $t$ and the next $j$ lose at least $1-s$. Thus $G(t)/j-a\le\max(-a,s+q(1-t))$. In particular
\[
 m\le s,\quad h\le s-rq\ \text{if }p\ge r\text{ or }s\ge r,\quad
 l\le s+rq\ \text{if }s\ge r. \tag{Q}
\]
If $s\le r$, the first $j+1$ each lose $1-r$ at the low price and the tail loses at least the fraction $(1-r)/(1-s)$ of its mass, at least $j(b-q)_+$ before clipping. Consequently
\[
 l\le r(1+b)-(1-r)(b-q)_+s/(1-s). \tag{T}
\]

\section{Proof by cases}
Assume $D>0$. We defer all cases with $j=1,s\ge r$ to the last subsection.

\subsection{Small $p$}
If $p\le r$, put $f=p/(1+p)$. By (P),
\[
 0<D\le(1/2+r)bf-(1+r)p,\quad
 b>b_0=\frac{(1+r)(1+p)}{1/2+r}\ge3/2.
\]
For $s\le r$, (T) gives
$D\le\beta m-(1+r)p-(1-r)(b-q)_+s/(1-s)$.
If $b\le2$ use $m\le2p$ and $2\beta\le1+r$. Otherwise use $m\le s$, $b-q\ge1$ and $\beta\le1-r$.

For $s\ge r,j\ge2$, the tail bound with $q\le1/2$ gives
$s\le1-(2b-1)/(n-1)\le1-2/(n-1)$. Hence
\[
 D\le1-2/(n-1)-r/2-rb+\beta bf-(1+r)p.
\]
This decreases in $b$. At $b_0$, $\beta b_0 f\le(1+r)p$, leaving at most $1-2r-2/(n-1)<0$.

\subsection{Large $p$ and small $s$}
For $p\ge r$, (P) implies
$0<D\le(2+\beta)bp/(1+p)-r(1+p+b)$. Thus with $c=3/2+r$,
\[
 b>\frac{r(1+p)^2}{cp-r}\ge\frac{4r(c+r)}{c^2},
 \qquad (1-r)b\ge9/16.
\]
The denominator is positive by the preceding strict inequality. The middle comparison follows by squaring $c(1+p)-2(c+r)$. For the last, $4r(1-r)(3/2+2r)-9c^2/16$ is concave on $[1/3,1/2]$ and positive at both endpoints.

If $s\le r$, (Q) and (T), using $(1-r)s/(1-s)\le r$, give
\[
 D\le(1+\beta)s-r(p+q)-(1-r)(b-q)_+\frac{s}{1-s}
 \le(1+\beta)s-r^2-\frac9{16}\frac{s}{1-s}.
\]
Since $1+\beta\le(3/4+r)^2$, multiplying by $1-s$ gives
$(1-s)D\le-(r-(3/4+r)s)^2$.

\subsection{Large $p,s$ with $j\ge2$}
Now $p,s\ge r$. By (Q), $D\le(2+\beta)s-r(1+p+b)$, so
$p+b<1+3/(2r)\le11/2$. Also the tail bound gives
\[
 s\le 1-(2b-1)_+\frac{1-2r}{4r-1}.
\]
We prove the stronger assertion that $D\ge0$ is impossible here.
Under this weaker hypothesis the upper cutoff becomes $b\le11/2$.
The argument at the start of Section 4.2 uses only $p\ge r$ up to the
bound on $b$. With weak inequalities it yields, with $c=3/2+r$,
\[
 b\ge\frac{4r(c+r)}{c^2}\ge\frac52r,
\]
since $8(c+r)-5c^2$ is concave and nonnegative at both endpoints.
Use (Q) for $l,m$ and (P) for $h$, with $a\ge p$ and $q\le1/2$, to obtain
\[
\begin{aligned}
 D&\le (1/2+2r)s-r/2+(1-r)b-r(1+p)-\frac{(1+r)b}{1+p}\\
 &\le (1/2+2r)s-r/2+(1-r)b-2\sqrt{r(1+r)b}.
\end{aligned}
\]
Insert $s\le1-(2b-1)(1-2r)/(4r-1)$, valid since $b>1/2$.
The resulting function is convex in $b$ (affine minus a square root).
It suffices to bound its values at the two endpoints.
\begin{itemize}
\item For $b=5r/2$, $(5r-1)/(4r-1)\ge3/2$, so the substituted
upper bound on $s$ is at most $3r-1/2$. We obtain
\[
 f(r)=\tfrac72r^2+\tfrac52r-\tfrac14-2r\sqrt{5(1+r)/2}.
\]
This is convex since $(r\sqrt{1+r})''=(4+3r)/(4(1+r)^{3/2})\le1$.
Its endpoint values $35/36-2\sqrt{10/3}/3$ and
$15/8-\sqrt{15}/2$ are strictly negative.
\item For $b=11/2$ use $4r-1\le1$ to bound the substituted $s$
by $20r-9$. We obtain
\[
 g(r)=(1/2+2r)(20r-9)-r/2+11(1-r)/2-2\sqrt{11r(1+r)/2}.
\]
This is convex because $\sqrt{r(1+r)}$ is concave.
At $r=1/3$ it equals $7/9-2\sqrt{22}/3$ and at $r=1/2$ it is
$4-\sqrt{33/2}$, both negative.
\end{itemize}
The endpoint estimates need not correspond to feasible rows. Indeed,
they bound the convex extension on the entire interval.
Thus $D<0$ throughout this case.

\subsection{The first prefix when $s\ge r$}
Here $q=1$, $b\le1+n(1-s)$, and $l\le s+r$, $m\le s$, $h\le s-r$. Count the entries of $P$ strictly above each price. At the low price, counts zero or one give $l\le r$, count two gives $l\le\min(a+2r,b-1+2r)$ by the entry and mass bounds, and larger counts give $l\le b-2+3r$. At the middle price counts at most two give $m\le a$ and larger counts give $m\le b-2$. Thus
\[
 \beta m\le ra+r(b-2)_+,\qquad
 l\le\begin{cases}r(1+b)+\min(a,r)&b\le2,\\3r&b\ge2.\end{cases}
\]
Indeed for $b\ge2$, $s\le1-1/n\le2r$. For $b\le2$ only low count two and $b\ge1$ need elaboration. The excess over $r(1+b)$ is at most $a$ and, writing $y=b-1$, at most
$\min((1-r)y,1-r-(r+1/n)y)$. This is at most $r$ by splitting at $y=r/(1-r)$ and using $(1-2r)^2\le2r^2$.

If the high count is zero or one then respectively $h=-a$ or $h\le-r$, so the displayed bounds give $D\le0$. For count two let $z=\min(a,b-1)$. Then $h\le z-2r$ and $a+b\ge1+2z$, so
\[
 D\le(1+\beta)s-3r+(1-2r)z.
\]
For $s\le2r$ use $z\le n(1-s)$ to obtain $D\le s/2-r$. For $s>2r$ we have $b-1<2r$. The middle count is at least two. At two it gives $m\le z$, and above two $m\le b-2\le z$. Substitution yields
$D\le s-3r+z/2\le s-3r+n(1-s)/2\le0$, since the last expression vanishes at $2r$ and has nonpositive slope.

Finally a high count of at least three gives
\[
 D\le(1+\beta)s-rb+\min(b-2-3r,s-r).
\]
Maximizing over $b$ at $2+2r+s$ gives the increasing bound
$(3/2+r)s-3r-2r^2$. Using instead $b\le1+n(1-s)$ in the first branch gives the decreasing bound
$(1+\beta)s+(1-r)(1+n(1-s))-2-3r$.
They intersect at $s=4r^2+2r-1$, with value
$(r-1/2)(4r^2+8r+3)\le0$. This completes the lemma.

\section{Attainment and the odd ranks}
Put $x=2n+1$, $t=n+1$. Take $m$ independent blocks with alternatives
\[
 P=(x,x,0,\ldots,0),\qquad Q=(3n+1,\underbrace{1,\ldots,1}_{n+1}),
\]
and $m+e$ fixed singleton blocks of mass $t$ each. The first two minimum prefix increments of each variable block are $x,t$, and the others are at most $t$. Thus the fixed value before normalization is $mx+(m+e)t$. After observing the rows, take both leading entries of each $P$, the first of each $Q$, one singleton per $Q$ and $e$ additional singletons. This gives $2mx+et$ because $3n+1+t=2x$. All rows equal to $P$ force equality. Dividing the gain $mn$ by total mass $m(5n+3)+et$ proves the theorem. In particular the odd-rank shortfall from $C_d$ is at most
\[
 \frac{n(n+1)}{(5n+3)(m(5n+3)+n+1)}.
\]
This odd-rank construction will only supply a preliminary rate.

\section{Why one price loses sharpness}
Here $m$ denotes the vector of successive increments of the minimum prefix curve. For this block write
$a(u)=E_m(u)$. For two alternatives $P,Q$ put $J=P\vee Q$,
their majorization supremum. The prefix curve of $J$ is the least
concave majorant of the maximum of the two prefix curves.
The line $iu+\max(E_P(u),E_Q(u))$ lies above both curves,
so $E_J(u)=\max(E_P(u),E_Q(u))$. Consequently
\[
 E_{P\oplus Q}(u)-E_{m\oplus J}(u)=G(u)-a(u).
\]
This identifies the threshold slack of the direct-sum inequality
in \cite{stevins}. For the two variable rows of Section 5 alone,
scaled by $1/(n+1)$, price one minimizes the rank-two fixed objective.
Here $G(1)-a(1)=t$ with $t=n/(n+1)$ and block mass $2+2t$.
Thus this single-price relaxation costs $t/(2+2t)>C_d$ for $d\ge3$,
although the actual gap with just one block is zero.
The added unit singleton in Section 5 raises the total mass to
$3+2t$ and makes the gap $t$.

\section{Equality and the parity of the rank}
We now assume $d\ge3$, $k\ge1$ and use the abbreviations
\[
 n=d-2,\quad t=\frac{n}{n+1},\quad c=1-t,\quad C=\frac{n}{5n+3}.
\]
Write $x\succeq y$ for equal mass and $F_i(x)\ge F_i(y)$ at every index. Exponents in parentheses denote repetitions.

\begin{theorem}
For every odd $k$, $\Delta_k(d)<C$. For $k=2m$ the maximum is $C$. Equality holds precisely for the following families, up to a common rescaling, zero blocks and permutations.
\begin{enumerate}
\item There are $m$ active blocks. Each contains both rows
\[
 P_*=(1+t,1+t,0,\ldots,0),\qquad
 Q_*=(1+2t,c^{(d-1)}).
\]
Every row majorizes at least one of these two.
\item Reserve masses $j$ are positive integers summing to $m$. Each such $j$ is at most $d$. Each contains the row $R_j=(1^{(j)},0,\ldots,0)$. Every row $X$ in such a block satisfies
\[
 \max_{0\le i\le j}\{F_i(X)+(j-i)c\}\ge j. \tag{R}
\]
\end{enumerate}
The common multiplier returning these rows to total mass one is $1/[m(3+2t)]$.
\end{theorem}

\section{Compactness and an explicit separation}
If more than $k$ blocks occur, retain the $k$ largest minimum first entries, breaking ties arbitrarily. For $A_k$ any slots used outside can be moved to unused retained blocks, since every minimum-prefix increment outside is at most the corresponding minimum first entry by concavity. For $B_k$ set each discarded block to its first-prefix minimizer. The $k$ retained first entries dominate all discarded entries in every retained realization. Thus both values are preserved before normalization. Rescaling the retained mass to one can only increase the gap.

In each retained block keep a minimizer of every positive prefix. This preserves $A_k$ and cannot decrease $B_k$. Pad to $k$ blocks with $d$ rows each of length $d$, repeating rows and using zero blocks as needed. Padding cannot change a feasible optimum as all entries are nonnegative. The resulting parameter space is compact, given by order, nonnegativity, equal row masses within blocks and total mass one. Both values are continuous finite minima and maxima of linear forms. Hence the supremum is attained.

In fact, with $N=kd^2$, every odd $k$ satisfies
\[
 C-\Delta_k(d)\ \ge\ \frac{1}{(5d-7)N^{N/2}}. \tag{1}
\]
Indeed partition the parameter space by ordering all linear forms obtained by choosing one row per block and an allocation. Both values select single forms on each closed cell, since the sum of prefix minima is the minimum over joint row choices. A maximizing vertex solves $N$ independent equations with coefficients in $\{-1,0,1\}$ and integer right sides. The determinant bound and Cramer's rule give a common denominator at most $N^{N/2}$. Once equality is excluded, subtraction gives (1).

\section{Local equality}
We use the three-price lemma and notation of Sections 2--4. At a minimizing fixed price $u$, equality in the global bound forces $u>0$ (at zero the local bound has positive slack for positive mass). Divide all entries and prices by $u$. With $r=1/3$ for $d=3$ and $r=t/2$ otherwise, write
\[
 E_X(v)=\sum_i(X_i-v)_+,\quad G(v)=\min_X E_X(v),\quad
 (L,M,H)=(G(1-r),G(1),G(1+r)).
\]
Write $a_0=\max_i(\min_X F_i(X)-i)$ including $i=0$.
The three weights in Sections 2--4 are strictly positive. Thus every block attains its local inequality and
\[
 k(1-r)+\sum L=k+\sum M=k(1+r)+\sum H=B_k \tag{2}
\]
in rescaled units. At any of the three prices, any choice of local minimizing rows must have at most $k$ entries strictly above the price and at least $k$ at or above it. Indeed the selected rows attain the threshold upper bound on their top-$k$ sum by (2), which requires exactly this count condition.

\begin{lemma}
Each positive block attaining local equality has one of the following descriptions.
\begin{enumerate}
\item A reserve of mass $j$ containing $R_j$, with $(L,M,H)=(rj,0,0)$.
\item An active pair of witnesses
\[
 P=(1+z,1+z,0,\ldots),\quad Q=(1+z+s,(1-s)^{(d-1)}),
\]
where $r\le z\le t$, $s=1-z/n\ge z$, $a_0=z$ and
$(L,M,H)=(z+s+r,2z,2z-2r)$. Here $Q$ realizes $L$ and $P$ realizes $M,H$.
\item Only in dimension three, $M>0$, $H=0$ and a row strictly below $1+r$ in every coordinate.
\end{enumerate}
\end{lemma}
\begin{proof}
For $d=3$ use Section 2.1 in units three times as large.
The reserve cases have all nonzero entries equal to three in the
first witness. For $0<a<1$ the first witness has both nonzero entries
$3+a<4$ and $M=2a>0$. For $1\le a\le3/2$ divide the two witnesses
and the three excesses by three and put $z=a/3$, $s=1-z$.
These are precisely the required active data.

For $d\ge4$ we detail the changes to Sections 3--4 when the normalized defect $D$ is zero. In the endpoint $j=0$ the first witness has entries at most one. Equality in $(x-1+r)_+\le rx$ for those entries forces zeros and ones. At $j=d$ equality requires $W=d$ and the last witness consists of ones. In either case the reserve conclusion follows.

In the interior use the same $j,P,Q,p,s,a,b,q$ as Sections 2--4. In particular $p=P_j-1$, $s=1-Q_{j+1}$, $a=\min(a_0/j,W/j-1)$ and $b=W/j-1-a$. Equality requires $a=a_0/j$. If $a=0$, $F_j(P)=j$ and $P_j\ge1$ imply every entry is at most one, giving the reserve case as before.

Assume $a>0$. For $p\le r$ outside the deferred case $j=1,s\ge r$, the estimate in Section 4.1 retains the extra term $-r(a-p)$, excluding $p=0$. Thus $b\ge b_0$. The small-$s$ estimates are strict since $2\beta<1+r$ and $p>0$, or since $1-r\ge\beta$ leaves the term $-(1+r)p$. For $s\ge r,j\ge2$ the final bound there is strictly negative even at $b=b_0$.

For $p\ge r,s\le r$ outside the deferred case, Section 4.2 still gives $(1-r)b>9/16$ by strict positivity of the endpoint polynomial. The square estimate is therefore strict for $s>0$, and $s=0$ leaves $-r^2$. For $p,s\ge r,j\ge2$ Section 4.3 already excludes $D\ge0$.

It remains to analyze $j=1,s\ge r$. Count entries of $P$ strictly above $1+r$. Counts zero and one are excluded since the middle bound $\beta m\le ra+r(b-2)_+$ of Section 4.4 is strict for $a>0$ and $\beta<r$ (here $m=M-a$). Counts at least three give the strictly negative intersection bound there. At count two put $z=\min(a,b-1)$. The bounds in Sections 2--4 read
\[
 D\le\begin{cases}
 s/2-r & s\le2r,\\
 s-3r+n(1-s)/2 & s>2r.
 \end{cases}
\]
Thus $s=2r$ or $n=2$ and $s>2r$. In both derivations equality requires $a+b=1+2z$, $z=n(1-s)$, $H-a=z-2r$ and $L-a=s+r$. Hence $a=z$, $b=1+z$. The two high entries of $P$ must sum to $2+2z$ and each is at most $1+z$, forcing the stated row and $z>r$. The tail bound on $Q$ is saturated, so its last $n$ entries equal $Q_2=1-s$, giving the stated first entry. The middle bound is tight as well, giving $M=2z$ since at $s=2r$ we have $s=z$. This proves the list.
\end{proof}

\section{Global rigidity}
Let $v$ count active pairs, and $J$ be total reserve mass. At the high price use $P$ for each active block, $R_j$ for reserves and the strictly subthreshold witnesses in the third case. The count condition gives $k\le2v$ even if entries tie. But (2) gives
\[
 rk=\sum(M-H)=2rv+\sum_{\rm third} M.
\]
Thus there are no third cases and $k=2v$. This proves odd-rank strictness by compactness. At the low price choose the active $Q$ rows and the reserves $R_j$. Since $s\ge t>r$ in the active cases, there are exactly $v+J$ entries above the price with no ties. Thus $k=v+J$, giving $J=v$. Now
\[
 rk=\sum(L-M)=r(v+J)+\sum_{\rm active}(s-z).
\]
Every summand $s-z$ is nonnegative, so each vanishes. Solving $z=s=1-z/n$ gives $z=t$. This explains why local equality alone does not establish the classification.

\section{Additional rows and sufficiency}
For an active block $M=2t$, so every row $X$ satisfies $E_X(1)\ge2t$. If at least two entries exceed one, mass $2+2t$ forces exactly two and no residual mass, so $X\succeq P_*$. Otherwise $X_1\ge1+2t$, which implies $X\succeq Q_*$ by averaging the remaining entries.

To see necessity of (R), take all active rows equal to $Q_*$ and all reserves except one equal to $R_j$ of their respective sizes. Replace the remaining reserve by $X$ of mass $j$. By (2) the target is $m(2+2t)$. Outside $X$ there are $m$ leading entries $1+2t$, $m-j$ ones and then entries $c$. Using $i\le j$ entries of $X$ requires $F_i(X)+(j-i)c\ge j$ to meet the target. Using more than $j$ drops at least one outside entry of size at least one, while $F_i(X)\le j$, so cannot meet it.

Conversely, the fixed optimum equals $m(2+t)$ by assigning two slots to each active block. Indeed the active minimum prefixes equal those of the two-row family, with increments $1+t,1,c,\ldots$ and the reserve prefixes are bounded above by those of $R_j$. For the adaptive lower bound, replacing active rows by rows they majorize can only decrease the top sum. Suppose $q$ of the replacements are $Q_*$. Take both leading entries from every $P_*$ and the first from every $Q_*$. The remaining $q$ slots must supply at least $q$. By (R), adjoining $j$ copies of $c$ to each reserve gives a top-$j$ sum at least $j$. Pooling gives a top-$m$ sum at least $m$, hence a top-$q$ sum at least $q$ by averaging. For $q>0$ the actual $Q_*$ tails supply at least $q$ copies of $c$, enough to reproduce this top-$q$ sum. For $q=0$ nothing remains to prove. All $P_*$ and standard reserves give equality. Normalization gives the claimed gap.

\paragraph{Consequences.}
Among equality cases the minimum number of positive blocks at rank $2m$ is exactly $m+\lceil m/d\rceil$ by packing reserve units. Literal uniqueness fails. One can add $(2+2t,0,\ldots)$ to any active family. Even reserves need not be fixed. For $m\ge2$ one may include a reserve of mass two and add $(2-c,c/2,c/2,0,\ldots)$ alongside $R_2$, satisfying (R) at $i=1$. The required witnesses can therefore coexist with other realizations.

\section{The asymptotic cost of an unmatched slot}
For the asymptotic argument we allow arbitrary total mass $W=\sum w$,
where $w$ denotes a single block mass. Write $A,B$ for the unnormalized
values at rank $k$. Then $\Delta_k(d)=\sup(B-A)/W$ over $W>0$. Recall
\[
 t=\frac{d-2}{d-1},\quad c=1-t,\quad S=3+2t,\quad C=t/S.
\]
For a single block put
\[
 a=\max_i(\min_X F_i(X)-i),\qquad
 G(v)=\min_X\sum_j(X_j-v)_+,\qquad V(x)=G(1+x)-a-Cw.
\]
Allow zero blocks and zero padding to make the requested rank feasible. Define
\[
 D=\sup_{x\ge-1}\left[-kx-\sum V(x)\right]=CW+k+\sum a-B,
 \qquad b_m=\inf_{k=2m+1} D, \tag{S1}
\]
where the infimum ranges over all block families without total mass normalization. The identity follows by minimizing the top-$k$ threshold formula over both rows and price. As in Section 2, $A$ is the minimum over prices of the fixed dual objective. Thus $D\ge CW+A-B$, with equality when price one minimizes that objective.

\begin{theorem}
Writing $\eps_m=C-\Delta_{2m+1}(d)$, we have
\[
 \lim_{m\to\infty}m\eps_m=\gamma_d
 =\frac{\inf_{j\ge0}b_j}{S}
 =\frac{C-\sum_{j=0}^{\infty}(b_j-b_{j+1})}{S}>0. \tag{S2}
\]
The terms $b_j$ are rational finite optimization values. In particular $0<\gamma_d\le C/S$.
\end{theorem}

\section{Removing the normalization}
Retain the $k$ largest minimum first entries and a minimizer of each prefix per retained block. As in the equality analysis above, the first step preserves $B$ and the second cannot decrease it. Neither increases $D$, since discarded charges $a+Cw$ are nonnegative. Repeating rows and padding yields $k$ blocks of $d$ rows each. For $D\le1$ the price-one bound gives $D\ge CW-kd$ since $a\ge w-d$ and $B\le W$. Thus $W\le(1+kd)/C$ suffices. Partition this compact rational polytope by all prefix orderings, the maxima defining $a$, and all orderings of joint allocation sums. On each cell (S1) is affine. This gives an explicit finite rational LP prescription for $b_m$.

A standard active block offers
\[
 P_*=(1+t,1+t,0,\ldots),\qquad Q_*=(1+2t,c,\ldots,c).
\]
A standard reserve $R_j$ consists of $j$ ones and zeros. Adding one active block and $R_1$ increases rank by two and mass by $S$. On $I=[-t,t]$ the profiles are
\[
 V_*(x)=\min(-2x,-x)+C,\qquad V_{R_j}(x)=j(-x)_+-Cj.
\]
Their paired sum for $j=1$ is $-2x$. Outside $I$ the paired sum plus $2x$ is at least $\operatorname{dist}(x,I)$ for $x\ge-1$, by direct substitution. Hence $b_m$ decreases weakly. At rank one $A=B$ and $D\ge CW+(1-W)_+$, so $b_0=C$ by $R_1$.

\section{A sharpened local inequality}
Let $r=1/3$ for $d=3$ and $r=t/2$ otherwise. Write $L,M,H$ for $G$ at $1-r,1,1+r$. Start with the positive probabilities on these three prices in Section 2. They have mean one and satisfy $\mathbb E G\le a+Cw$. For Sections 14--15 restrict to the finite reductions of Section 13. Use only prefix witnesses, with the redundant full-mass witness chosen by repetition.

We change the expectation twice, each time by a sufficiently small positive rational multiple of the indicated expression. First add
\[
 G(1+r/2)-(M+H)/2.
\]
On the old equality set this is nonpositive. For reserves use $R_j$, and for the active alternatives of the equality analysis above use the row $(1+z,1+z,0,\ldots)$ with $z\ge r$. For the exceptional three-dimensional cases Section 2.1 gives
that same row with $0<z<r$, $M=2z,H=0$ in price-one units.

For these exceptional rows the change is at most $2(z-r/2)_+-z<0$.

Next choose
\[
 v_0=\tfrac12\big(c+\min(1-r,1/(d-2))\big),\qquad
 \lambda=(1-v_0)/r>1.
\]
Add a small positive multiple of
\[
 G(v_0)-\lambda L+(\lambda-1)M.
\]
For reserves this is nonpositive. For the remaining active witnesses in the equality analysis above we have $L=z+s+r$, $M=2z$, $s\ge t$, $s\ge z$. Their second row has leading entry $1+z+s$ and tail $1-s\le c$. The change is at most $-(\lambda-1)(s-z)$. Thus equality now forces $z=s=t$. Both changes preserve total probability and mean, and all five prices retain positive weights.

Here and below these small choices are effective. On $w\le (d+1)/C$ subdivide into finitely many rational polytopes on which the quantities are affine. At every vertex of zero old slack the change is nonpositive. At the other vertices take less than the minimum positive ratio of slack to positive change, also preserving all old positive probabilities. Outside this compact set any probability law on the prices gives slack at least $Cw-d>0$. This proves the assertion without a smoothness assumption.

\subsection{A linear error bound}
Put $\sigma=a+Cw-\mathbb E G\ge0$. Assign each block a label $*$ or $j=0,\ldots,d$. Define its error $e$ as the smallest of the following sums of absolute deviations, using the minimizing label.
\begin{itemize}
\item In every label include deviations of $w,a,L,M,H$ from their standard values.
\item For $*$ include the $\ell^1$ deviations of the designated first and second prefix witnesses from $P_*,Q_*$.
\item For $j>0$ include the $\ell^1$ deviation of the witness for prefix $\max(1,j-1)$ from $R_j$. For $j=0$ include no row.
\end{itemize}
Then $e\le K_0\sigma$ for an effectively computable rational $K_0$. To see this, first check that $e=0$ on the new equality set. In the active case $M=2t$ and mass $2+2t$ force any row to have either two entries carrying the full mass or one leading entry at least $1+2t$. The first and second prefix caps force the designated rows to be $P_*$ and $Q_*$ respectively. In a reserve $a=0$, $w=j$, $G(v_0)=j(1-v_0)$. For $j=1,2$ the first witness is capped at one, forcing $R_j$ by equality in the clipping bound. For $j\ge3$ the $(j-1)$st witness has at least unit mass after that prefix. Its $(j-1)$st entry is at least $1/(d-j+1)>v_0$. If only $j-1$ entries exceed $v_0$, its excess is too small. More than $j$ also gives too little. Exactly $j$ must carry all the mass, and the prefix cap forces $R_j$.

Refine the compact subdivision to make $e$ affine on each cell. Take the largest vertex ratio $e/\sigma$ at positive slack. Outside the compact region use $e\le5w$ from label zero and $\sigma\ge Cw/(d+1)$. This proves the bound. It also gives
\[
 V(x)\le V_{\rm label}(x)+e\qquad (x\in I) \tag{S3}
\]
by the selected rows and the Lipschitz property of clipping in $\ell^1$.

\section{Integer obstruction and convergence}
Write $v$ for the number of active labels and $J$ for the sum of reserve labels. With $p$ the smallest of the five probabilities, the function $D+kx+\sum V(x)$ is nonnegative and has expectation $D-\sum\sigma$. At any sampled price it is at most $D/p$. Subtract the values at the middle and high prices, then at the low and middle prices. The definitions of $e$ give
\[
 \sum e\le K_0D,\quad
 |k-2v|,\ |k-v-J|\le (1/p+K_0)D/r.
\]
Consequently we can fix a rational $K\ge 10$ such that
\[
 \sum e+|k-2v|+|J-v|+|W-kS/2|\le KD. \tag{S4}
\]
For example $K=10+10K_0+10(1/p+K_0)/r$ suffices. Odd $k$ forces $D\ge1/K$.

For minimizers of $b_m$, (S4) yields $W=mS+O_d(1)$ and $\eps_m\le b_m/W$ for large $m$. Conversely choose a normalized optimizer of the gap as in the equality analysis above, retaining at most $k$ blocks and the prefix witnesses. A minimizing fixed price is positive for large $m$, since the gap is positive. Rescale to make it one. Then $D=W\eps_m$, and $\eps_m=O_d(1/m)$ from standard padding. By (S4), $|W-kS/2|\le KW\eps_m$, whence $W=mS+O_d(1)$ again. Since $D\ge b_m$, this proves $m\eps_m=b_m/S+O_d(1/m)$ and (S2).

\section{The exact defect at unit price}\label{sec:exact}
Throughout the rest of the paper set
\[
 n=d-2\ge1,\quad t=\frac n{n+1},\quad C=\frac n{5n+3},\quad
 q=\frac n{n^2+n+1},\quad T=1-q .
\]
\begin{theorem}\label{thm:exact}
For every integer $m\ge1$ the value in (S1) is $b_m(d)=CT$.
It is attained by a finite collection of blocks with at most two
rows per block.
\end{theorem}
We write $b=CT$ through Section 19. The upper construction uses
\[
 P_a=(1+a,1+a,0,\ldots),\qquad
 Q_a=(2+a-a/n,(a/n)^{(n+1)}),\qquad 0\le a\le n .
\]
The charge parameter of this pair is $a$ by its first two prefixes
and the inequality $a/n\le1$.

\section{A common upper construction}
Take two such families with parameters $A=t(1+q)$ and $q$. We have $A/n=q/t$, $A/t-1=q$ and $A\ge q$. At rank three the minimum is $3+2A+q$. For two $P$ rows take two entries of $P_A$ and one of $P_q$, giving equality. For $P_A,Q_q$ the same allocation suffices. For $Q_A,P_q$ take one and two entries, using $(Q_A)_1=1+2A-q$. For two $Q$ rows take both heads and one tail of size $A/n$. Substitution yields
\[
 D=4C-(1-2C)A+2Cq=C(1-q).
\]
Add $m-1$ copies of the pair consisting of a family with parameter $t$ and a unit singleton. Each pair has rank-two minimum $2+2t$, equal to two plus its charges. Assigning separate quotas proves that the combined defect cannot increase.

\section{The pivot argument in small dimensions}
We now prove the lower bound for $1\le n\le3$. In Sections 18--19 the symbol $T$ is local to the low-price distribution. Select a row minimizing the first prefix of each block. Let $u$ denote its second entry minus one. Add zero blocks as necessary and order the blocks by decreasing $u$. Take $z$ equal to the $(m+1)$st score clipped to $[0,Z]$. Let $1/3\le\ell\le1$, $p=C/\ell$, and use offsets $-\ell,0,z$ with probabilities $p,3C-p,1-3C$. The mean offset is $\mu=(1-3C)z-C$. Put $V_{\rm av}=\mathbb E V$. More generally the low prices can be any distribution of total
weight $3C$ with weighted sum $2C$, keeping the high price and mean.
The sufficient local inequalities are
\begin{align}
 u\ge z&\ \Longrightarrow\ V_{\rm av}+2\mu\le0, \tag{M1}\\
 u\le z&\ \Longrightarrow\ V_{\rm av}\le0, \tag{M2}\\
 u=z&\ \Longrightarrow\ V_{\rm av}+\mu+b\le0. \tag{M3}
\end{align}
Assume $\mu(Z)\ge b$. For an unclipped pivot apply (M1) to the first $m$ blocks, (M3) to the pivot and (M2) to the rest. Then $D\ge-k\mu-\sum V_{\rm av}\ge b$. If the pivot is strictly below zero, all scores satisfy (M2) or (M1) at zero. Apply (M1) only to the strictly positive scores, at most $m$ of them, giving $D\ge C$. If it is strictly above $Z$, at least $m+1$ scores satisfy (M1). Applying it to all scores above $Z$ gives $D\ge\mu(Z)$. These arguments also handle ties using the weak inequalities.

\section{An analytic pivot lemma for dimensions three through five}
We prove (M1)--(M3) with a modified price law. Write
\[
 K=1/C-3=2+3/n,\quad Z=(2-q)/K,\quad U=1+z,\quad 0\le z\le Z .
\]
We list actual prices, with weights divided by $C$. Use weight $K$
at $U$ and total weight three at prices in $[0,1]$, with weighted
sum two there. Thus $\mu=C(Kz-1)$ and $\mu(Z)=b$ as required.
For $z\le q$ take the single low price $L=2/3$. Otherwise use
\[
 L=\frac{1+z}{n+1},\qquad
 p=\frac{1}{1+1/n-1/(n+1)},\qquad
 T=\frac{2-pL}{3-p}
\]
with weights $p,3-p$ at $L,T$ respectively.
The second branch occurs only for $n=2,3$. Here $p\le1$,
$L\le2/3\le T\le1$. Some useful constants are
\[
\begin{array}{c|cccc}
 n& K&q&Z&\text{lower bound on }L\\\hline
 1&5&1/3&1/3&2/3\\
 2&7/2&2/7&24/49&3/7\\
 3&3&3/13&23/39&4/13
\end{array}
\]
In all cases $L\ge U/(n+1)$.

\subsection{Low-price accounting}
Let $P,Q$ minimize the first and second prefixes, respectively,
and use $u=P_2-1$ as in Section 18. Write $H=G(U)$,
$B_0=w-2-a$, $S=H-a+2z$. Throughout this section $B_0$ is a
local mass parameter. With $\lambda_v$ the low weights above put
\[
 R=\sum_{v\ {\rm low}}\lambda_v G(v)-w,\quad
 R_X=\sum_{v\ {\rm low}}\lambda_v E_X(v)-w,\quad
 e_X=E_X(1)-a,\quad c_X=\#\{i:X_i>1\}.
\]
Then $R\le R_X$ for each row, and
\[
 R_X=2(a+e_X)-\sum_{X_i\le1}\rho(X_i),\qquad
 \rho(x)=x-\sum_{v\ {\rm low}}\lambda_v(x-v)_+
 \ \ge\ \min(x,L,2-2x)\quad(0\le x\le1).
\]
Indeed $\rho=x$ below $L$, has slope $1-p\ge0$ between
the two prices when distinct, and equals $2-2x$ above the last.
It suffices to prove the three estimates below.
\begin{align}
 u\ge z &: \quad R-2a+KS\le a+2, \tag{A1}\\
 u\le z &: \quad R-2a\le a+K\min(a,z), \tag{A2}\\
 u=z &: \quad R-2a\le a+q. \tag{A3}
\end{align}
In fact $V_{\rm av}/C=R+KH-(K+3)a$. For (A2) use
$H\le(a-z)_+$ from $P$, and for (A3) also $a\ge z$.
For (A1) the reformulation is exact.

We record two bounds from a row $X$ minimizing prefix $i$.
For $c_X\ge i$,
\[
 e_X\le\min\{(c_X/i-1)a,\ B_0+2-c_X\}. \tag{A4}
\]
This uses the average of the first $i$ entries and total mass.
If $X_i\ge1$, $a\ge z$ and $S>z$, then $H>a-z\ge0$,
and this row must have more than $i$ entries above $U$. With between one and $i$ such entries the excess is at most
$a-z$ by the prefix cap and $X_i\ge1$. If all $c_X$ entries
above one exceed $U$, then $S\le e_X-(c_X-2)z$.

For $Q_2=v\le1$ with $Q_1\ge1$ and $B_0>0$, one has
$v\ge B_0/n$, $Q_1\le2+a-v$, and tail mass at least $B_0+v$.
The penalty per unit mass at or below $v$ is at least
$\min(1,L/v,2/v-2)$. Hence
\[
 R-2a\le 2-2v-(B_0+v)\min(1,L/v,2/v-2). \tag{A5}
\]
In particular, if $B_0\ge q+2/3$ then $R-2a\le q$,
and if $B_0\ge2$ then $R-2a\le0$. Indeed the three branches
are bounded by
\[
 2-(1+3/n)B_0,\qquad 2-L-2\sqrt{2B_0L},\qquad 0 .
\]
For the first assertion use $q\ge3/13$, $L\ge4/13$,
$1+3/n\ge2$ and $2-4/13-2\sqrt{2(3/13+2/3)4/13}<3/13$.
The second follows by the same substitutions.
If $Q_1<1$, $R_Q\le0$ directly.

\subsection{The third prefix}
We give the estimate needed when $Q$ has too many large entries.
Let $X$ minimize prefix three, with $n=2,3$ and $h=B_0-1>0$.
If $c_X\ge3$ then (A4) gives $R-2a\le 2a/3$ since a count of five has $e_X\le0$ since $w\le d+a$.
If $c_X\le2$ then
\[
 R-2a\le\max\{0,\ 4-(1+6/(n-1))h,\
                    4-4h/(n-1)-(n+1)L\}. \tag{A6}
\]
Indeed the count zero is immediate. Otherwise $v=X_3\ge h/(n-1)$
and $v\le1$. Among the first three coordinates at most two are
at most one. Each such coordinate $x$ contributes an extra
$2(1-x)-\rho(x)$ above the baseline $2(x-1)$. This extra is
nonnegative and decreasing in $x$ in the weak sense, by its
low-price formula. The tail mass is at least $h$. Thus the desired
difference is at most
\[
 4-4v-(2v+h)\min(1,L/v,2/v-2).
\]
The first and third branches give the stated bounds. For the middle
branch $4-4v-2L-hL/v$ is decreasing for
$v\ge\max(L,h/(n-1))$ since $hL/v^2\le n-1$ there.
When $h/(n-1)<L$ evaluate at $L$, where the first branch agrees.
Otherwise evaluate at $h/(n-1)$. This proves (A6).

In particular, if $Q_2>1$ then $R-2a\le a+q$.
By (A4) only $c_Q=4$ with $2e_Q>a+q$ needs discussion.
This requires $n=3$, $e_Q\le a$, $e_Q>q$ and
$h\ge1+e_Q$. If $c_X\le2$, (A6) gives at most
$\max(0,2-2q-4L)\le2q<a+q$. The other case was already covered.

\subsection{Proof of (A2) and (A3)}
Put $x=\min(a,z)$ for $u\le z$. With $c_P\le3$ we have
$e_P\le2x$ by the head cap and score, so
$R-2a\le4x\le a+Kx$. A count of five gives $e_P\le0$.
If $c_P=4$ and $e_P>0$ then $B_0>2$, and
$R-2a\le6x$. When $a\ge3x$ this suffices.
Otherwise $Q_2\le1$ is covered by (A5), and $Q_2>1$
gives $R-2a\le2a\le a+Kx$ by (A4). This proves (A2).

Suppose now $u=z$, so $a\ge z$. We can assume
$2e_P>a+q$, since otherwise (A3) follows from $R_P$.
Also $Q_2\le1$ by the preceding subsection.
If $c_P\ge3$, $B_0\ge1+e_P>q+2/3$, so (A5) suffices.
Thus $c_P=2$ and, writing $e=e_P$,
\[
 q<e\le z\le a,\qquad e\le B_0 .
\]
In particular $z>q$ and the two low prices are distinct.
If $B_0-e>T$ use (A5) again. Otherwise the entire tail of $P$
has mass $B_0-e\le T$, so only its first two entries contribute at $T$.
At $L$ use $Q$. From $Q_1\le 2+a-B_0/n$ and the second prefix cap,
\[
 E_Q(L)\le\max(2+a-B_0/n-L,\ 2+a-2L,\ w-3L).
\]
Relative to counting only the first two entries of $P$ at both
prices this saves at least $p$ times
\[
 \min\{e+B_0/n-L,\ e,\ e-B_0+L\}.
\]
The baseline for $R-2a$ is $3e-B_0$. Each of the three savings
is at least $3e-B_0-a-q$. For the first use
$p((1+1/n)e-L)=e-q-p(z-e)/(n+1)$.
For the second and third use $(1-p)z\le q$, $pL\ge z-q$,
and $B_0\ge e$. Both scalar inequalities are weakest at $Z$
and follow by substitution in the table. This proves (A3).

\subsection{Proof of (A1) when $Q_2\le1$}
Here $a\ge z$ and $P_2\ge U$. The claim is immediate if
$Q_1<1$ since then $H=0$ and $S\le z$. Otherwise put $v=Q_2$.
The first two entries of $P$ lose $2U$ under clipping, so
$S\le B_0$. Also $S\le U-v$ by $Q_1\le2+a-v$ if $H>0$,
and by $S\le z$ otherwise. When $S\le0$ use $R_Q-2a\le2$.
For $S>0$ we have $S\le B_0\le nv$. By (A5) it suffices to show
\[
 KS\le a+2v+(B_0+v)\min(1,L/v,2/v-2). \tag{A7}
\]
First assume $S\le a$. For the first branch use
$(K-1)S=(1+3/n)S\le B_0+3v$.
For the middle branch we can take $v\ge L$.
Using $B_0\ge S$ and $S\le U-v$, it suffices that
\[
 (K+1)v+LU/v\ge(K-1)U .
\]
For $v\ge U/(n+1)$ replace $L$ by $U/(n+1)$.
The resulting left side is increasing there because $K+1\ge n+1$,
and equality holds at the left endpoint.
For the last branch the required inequality follows from
$(K+1-2/v)S\le2$. A nonpositive coefficient is harmless.
Otherwise substitute $S\le U-v$ and use
\[
 (K+1-2/v)(U-v)\le (K+1)U+2-2\sqrt{2(K+1)U}\le2,
\]
since $(K+1)(1+Z)\le8$.

If $S>a$, there must be at least three entries of $P$ above $U$,
since its first two are at most $1+a$. Write $c$ for this count.
Then $B_0\ge S+(c-2)U$, so $S\le(n-c+2)U/(n+1)$
by $B_0\le nv$ and $v\le U-S$.
For $n=1$ this is impossible. For $n=2$, $v\ge2S$,
and for $n=3,c\ge4$, $v\ge3S$, so $2v$ suffices.
For $n=3,c=3$ we have $S\le U/2$, $v\ge S$,
and $S\le2a-z$ by the head cap. The first branch follows from
$3v\ge3S$. In the middle branch $a\ge S/2$ and
$L\ge U/4\ge S/2$ suffice. The last branch follows from
$3S-a\le5U/4\le2$. This proves (A7).

\subsection{Proof of (A1) when $Q_2>1$}
If $S\le z$, the bound $R-2a\le a+q$ proved above suffices
because $Kz\le2-q$. Suppose $S>z$. The row $Q$ has at least three
entries above $U$. A full count above one cannot give $S>z$. Indeed, when all entries exceed one, $w\le d+a$,
and clipping at $U$ removes at least $d+z$ if $H>0$.
Thus $c_Q=3$ or $4$, $n\ge2$. Let $X$ minimize prefix three.
If $c_X\ge3$, it must have at least four entries above $U$ and
cannot have full count above one. Thus $n=3,c_X=4$,
$S\le e_X-2z$, $e_X\le\min(a/3,1)$ by (A4).
Now $2e_X+3S\le5e_X\le a+2$.

It remains to consider $c_X\le2$. Write $e=e_Q$.
If $c_Q=4$, then $n=3$, $e\le\min(a,1)$ and $h=B_0-1\ge1+e$.
If at least four entries exceed $U$, $S\le e-2z$.
If exactly three do, the fourth still exceeds one, giving
$S\le e-z$. Thus $S\le e$ in either case.
By (A6), $R-2a\le\max(0,2-2e-4L)\le2-2e\le a+2-3S$.

Finally suppose $c_Q=3$. We have
\[
 S\le e-z,\quad a\ge2e,\quad e\le h\le n-1.
\]
Using $Q$ alone proves (A1) if $Ke\le2+Kz$.
Otherwise $e>2/K+z$. It suffices by (A6) to compare its three
terms with $2-(K-2)e+Kz$, a nonnegative quantity.
For $n=2$ we have $e>4/7$, and both
$4-7e$ and $4-4e-3L$ are at most $2-3e/2$ since $L\ge3/7$.
For $n=3$, $e>2/3+z$ gives $4-4e\le2-e$.
The remaining comparison $4-2e-4L\le 2-e+3z$
follows from $e+4L+3z\ge2$. If $z\le q$ use $L=2/3$,
and otherwise use $L=(1+z)/4$ and $z>3/13$.
This completes the analytic proof of (M1)--(M3).

\section{Preprocessing and common prices}\label{sec:pre}
We now fix $n\ge4$ and an odd rank $k\ge3$. Return to $T=1-q$,
and set
\[
 K=1/C-3=2+3/n,\qquad h=1/K,\qquad U=1+h .
\]
In particular $2<K\le11/4$ and $4/11\le h<1/2$.
In each block write $w$ for mass and $a=\max_i(\min_X F_i(X)-i)$.
We call $a+Cw$ its charge. We seek $D/C\ge T$, with $D$ as in
(S1). A replacement that decreases $D$ is therefore sufficient.

If a block has any row with $E_X(1)\le a$, restrict to it, split it
into singletons and truncate them at one. The restriction cannot
decrease $B$, the sum of new excesses was at most $a$, and each
unit removed lowers $B$ by at most one while reducing charges by
$1+C$. Thus $D$ does not increase. Keep the resulting fixed
entries in $[0,1]$. All remaining variable blocks have $E_X(1)>a$
for every row.

\subsection{Three kinds of variable blocks}
Suppose first that some row $Q$ satisfies $F_2(Q)\le2+a$ and
$Q_2\le1$. Let $P$ minimize the first prefix. When $w\le3+2a$,
we use the following reduction.
Put $s'=w-2-a$. If $s'\le0$, a first-prefix witness is majorized
by concentrating the mass into a head capped at $1+a$ and a
remainder of at most one. The resulting deterministic block can
be treated as before. Otherwise obtain a row majorizing $Q$ with
head at least $1+a$, second entry at most one and second prefix
at most $2+a$. Transfer mass from the smallest
entries to the head if needed. The new second prefix is at most
$2+a$ because the transfer stops when the head reaches $1+a$.
Continue to call the new row $Q$.

If $s'\le a$, a first-prefix witness is dominated by
$(1+a,1+s',0,\ldots)$. Subtract $a-s'$ from both candidate heads,
giving a two-row block of parameter $s'$ and mass $2+2s'$.
The head of the new $Q$ remains at least $1+s'$.
Charges drop by $(1+C)(a-s')$ whereas the joint top sum can
drop by at most $a-s'$. This gives the form below with zero surplus.

Otherwise $0<e=w-2-2a\le1$. The row $(1+a,1+a,e,0,\ldots)$
majorizes $P$ by the head cap. If $e\ge Q_2$, remove mass $e$
from the smallest tail coordinates of $Q$ and place it in a
separate singleton. The tail has enough mass since $Q_1\le2+a$.
Concentration into a coordinate at least as large as every tail
entry increases all ordered prefixes weakly. Split off the same
singleton from the replacement for $P$ and reset $e=0$.
The remaining parameters are unchanged.
We are left with ordinary blocks of the form
\[
 P=(1+a,1+a,e,0,\ldots),\quad Q_1=2+a-u,\quad
 0\le e\le Q_2\le u\le1,\quad \sum_{i>1}Q_i=a+u+e .
\]
Their charge parameter is $a$ by the head and the prefix bounds.
For later use $a+e\le nu$. Increasing prefixes by majorization
in either row cannot decrease the worst joint top sum, since
each replacement realization dominates a corresponding old one.

We call these blocks \emph{ordinary}. In the other mass range
$w>3+2a$, keep the original block and its two witnesses. Call this
a \emph{tail block} and take $u=Q_2$. It satisfies
\[
 w=2+2a+b,\quad b\ge1,\quad P_1\le1+a,\quad
 Q_1\le2+a-u,\quad Q_2\le u\le1 .\tag{A}
\]
Here and below $b$ is a local mass parameter. In (A) we have
$nu\ge a+b$ by capacity and $Q_1>1$ by preprocessing.
Call a tail block small if $a<h$, and large otherwise.
If no second-prefix witness of the stated kind exists, leave
the block unchanged and call it an \emph{adjacent block}.
Strict unit excess is used only for unreplaced blocks.

\subsection{Tests on the entire instance}
For $0<x\le2/3$ write $\lambda=1/(1-x)$ and $R=x/(1-x)$.
Define the contribution at price $x$ by
\[
 J_x=w+(3+K)a-\lambda G(x)-(3-\lambda)G(1)-KG(U).
\]
The weights $C\lambda,C(3-\lambda),CK$ sum to one and have mean
price one on $x,1,U$. By (S1),
\[
 D/C\ge\sum_{\rm blocks} J_x . \tag{CP}
\]
A fixed entry $f\in[0,1]$ contributes nonnegatively by
$(f-x)_+\le(1-x)f$. In general, clipping a unit-price minimizer
gives $G(x)\le(1-x)w+xG(1)$, hence
\[
 J_x\ge (3+K)a-2G(1)-KG(U).
\]
Each use of (CP) employs a single price across the entire instance.
If one block pays at least one and all others pay nonnegative
amounts, the desired inequality follows since $T<1$.

\section{Counting the final slot}\label{sec:count}
We give a second lower bound for use when the common price tests
are inconclusive. A label is a counting device associated to a block.
Its score determines a high price. Label counts do not prescribe
how many entries of that block occur in the observed top sum.

\subsection{Paying for excess tail mass}
For $0\le z\le1$ write
\[
 A=1/t,\quad \kappa=K/3=2/3+1/n,\quad S=1+z,\quad
 M=1/3+q/6,\qquad v=\min(2/3,MS).
\]
For each ordinary block put $\eta=u-a/n$, $R=(a+u-S)_+$ and
$\mathcal T(l)=\sum_{i\ge2}(Q_i-1+l)_+$.
\begin{lemma}
For $0\le l\le1-v$ one has $\mathcal T(l)\le\eta+\kappa R+e/3$.
\end{lemma}
\begin{proof}
Assume $u>v$, since otherwise there is no tail excess. Put $s=a+u\ge u$. By the entry cap, $\mathcal T(l)\le(s+e)(1-v/u)$. Subtracting the desired bound leaves at most
\[
 s(A-v/u)-Au-\kappa(s-S)_++(2u/3-v)_+,
\]
using $e\le u$. For $s\ge S$ the slope is $1/3-v/u\le0$. At $s=u$ the expression is nonpositive since $v\ge1/3$. Thus it suffices to check
\[
 Au(S-u)+u(2u/3-v)_+\le Sv.
\]
For $v=2/3$ use $AS/4\le5/8$. Otherwise $v=MS$. The term without the positive part is bounded by $AS^2/4\le MS^2$. When the positive part is active, divide by $S^2$ and put $r=u/S$. The claim becomes
\[
 (A-2/3)r^2-(A-M)r+M\ge0 .
\]
With $x=1/n\le1/4$ its discriminant is
$x^2-(8/3+6x)q/6+q^2/36<0$, since $x^2/q=x(1+x+x^2)\le21/64$ and $q\le1$. This proves the lemma.
\end{proof}

\subsection{Even groups and the price pair}
Compare the high price $1+z$ with a low list using price $1-l$,
where $0\le z\le1$ and $0\le l\le1-v$. The weights are $CK,3C$.
The high list may be chosen separately. For the low list use a
particular realization and a top-$k$ selection in it. The two
upper bounds on $B$ may be averaged even if the rows differ.

For an ordinary block place a group of two labels at score $a$.

Every other variable block will receive an even number of labels
with one common nonnegative score per block. Fixed entries receive none.
Sort the groups by descending score, preserving groups on ties.
If the $k$th label exists and its score lies in $[0,1]$, use that
score as $z$ and assign the first $k$ labels. The pivot group is
assigned a positive odd number strictly less than its size. With
too few labels take $z=0$ and assign all of them. If the $k$th
score exceeds one, take $z=1$ and assign just the groups above one.

\subsection{The joint count}
Use $Q$ for ordinary groups assigned two and $P$ for those assigned
zero. For an ordinary pivot use either. Designate the heads of
ordinary $Q$ rows, the first two entries of ordinary $P$ rows,
fixed units and the entries at least one in every other low row.
For the latter rows, units in the tail may instead be optional.
All remaining entries are optional fractions except the tails of
ordinary $Q$ rows. Break ties in favor of designated entries.
Count as $c$ all designated entries and all selected optional
fractions. For accounting promote selected fractions $f$ to one
and delete unselected ones. This leaves a correction of $2(1-f)$
or $f$, respectively, in the lower bound on $D/C$. The selected
sum increases by $1-f$ with coefficient three and the mass term
increases by $1-f$ with coefficient one. Deletion only lowers
the mass term. These comparisons change neither the original
high-price estimate nor the parameter $a$.

Let $j$ denote the assigned number in a block and $c_i$ its
contribution to $c$. Write $w'$ for its comparison mass and
$E'$ for its low excess after promotion and deletion.
The block expression, before adding the corrections, is
\[
 a/C+w'-3E'(1-l)-K G(1+z)+j(3l-Kz)-(c_i-j)(1-3l).
\]
One may replace $G$ by the excess of a chosen high row. To recover a lower bound on
$D/C$, add the corrections and the two global terms
\[
 (c-k)(1-3l)+(k-\textstyle\sum j)(1-Kz).
\]
This follows by expanding the price terms. Indeed the low selected
sum is at most $k(1-l)+\sum E'(1-l)$ after the comparison.

For a nonordinary low row $X$ with only designated and optional
entries, $w'=c_i+E_X(1)$ and $E'=E_X(1)+c_i l$. Put
\[
 \rho(f)=\max(0,\min(f,2-2f)),\quad R_X=\sum_i\rho(X_i),
 \quad M_X=\max_i\rho(X_i).
\]
The net block contribution is at least
\[
 (3+K)a-2E_X(1)+R_X-KG(1+z)+j(1-Kz). \tag{C}
\]
In particular a fixed entry contributes nonnegatively.
When a selected fraction is displaced we may need its actual
correction separately. Reserving it means deleting its guaranteed
term $\rho(f)$ from (C). This costs at most $M_X$, even when
the actual correction $2(1-f)$ is much larger.
Notice also $R_X-2E_X(1)=w-3E_X(2/3)$.

For a fully assigned ordinary group put $R=(a+u-1-z)_+$.
The smaller high excess is bounded by $2(a-z)-R$, using $a\ge z$
and $u\le1$. The low excess of $Q$ is $1+a-u+l+\mathcal T(l)$.
Substitution leaves $3\eta+KR+e-3\mathcal T(l)\ge0$ by the tail lemma.
For zero labels the high excess vanishes and $P$ gives
$(1/C-4)a\ge0$ before optional corrections.
For an ordinary pivot $a=z$ with one assigned label, the corresponding
bounds are $1-z$ for $P$, and $-1+Kz+3\eta+e-3\mathcal T(l)$ for $Q$,
where $R=0$.

\subsection{What the other blocks must supply}
For the moment suppose the nonordinary groups together contribute
at least zero, and at least one if one of them pivots. We require
the zero bound even after reserving one optional correction when
an ordinary block pivots. Later we prove these conditions for the
sum of the groups, allowing some individual contributions to be
negative. The nonordinary low rows may be fixed before resolving
an ordinary pivot, so they stay the same in both comparisons.

With no pivot take $l=1/3$. The mismatch term is at least one
by parity, since $K-1\ge1$. For a nonordinary pivot use $l=1/3$
and its unit contribution. For an ordinary pivot with $z\le q$
use $P$, $l=1/3$, obtaining at least $1-q$.
\subsection{Resolving the final slot}
Suppose $z>q$ at an ordinary pivot. Use $Q$ there first. If the
number designated is at least $k$, switching to $P$ increases that
number by one, so $l=0$ gives at least $2-z$. Otherwise $c\le k$.
If $c\le k-2$, take $l=1-v$, obtaining
\[
 -1+Kz+2(2-3v)\ge1-q
\]
since $6v\le(2+q)(1+z)$ and $3/n\ge q$.

If $c=k-1$, one further slot uses an ordinary $Q$ tail or zero.
At $l=0$ its unit allowance can be replaced by $\max u$ among
these $Q$ rows (zero for an empty maximum), gaining $3(1-\max u)$. For every such row
$u\le (1+z+R)/(n+1)+\eta$ by $a+u\le1+z+R$.
Since $K\ge3/(n+1)$, the unused $3\eta+KR$ contributions give at least
\[
 -2+Kz+3(1-(1+z)/(n+1))\ge1-q .
\]
The right comparison is equality at $z=q$ and increases thereafter.

Finally $c=k$ with some selected optional fraction. Let $f$ be the
smallest such fraction. Every ordinary $Q$ tail and all omitted
fractions are at most $f$. Switching the pivot to $P$ displaces
$f$ and the new optional $e$ is at most $Q_2\le f$. We can retain
all other selected fractions by resolving ties. The count remains
$k$. Take $l=0$ for both lists. Count the full correction on $f$.

For an ordinary $P$ owner the preceding ordinary bounds ignored its
optional correction. For any other owner use the reserved estimate.
Thus the two bounds are
\[
 -1+Kz+2(1-f),\qquad 1-z+f.
\]
Their average with weights $1/3,2/3$ is $1+z/n\ge T$.
This proves the claimed sufficiency of the group conditions.
In the case $c=k-1$, the additional slot could use only an
ordinary $Q$ tail or padding, since every selected optional entry
was already counted in $c$.

\subsection{A group with a loss allowance}\label{sec:lift}
Suppose an extra block has $0<r\le h$, a low row $X$, and a number
$L\ge0$ such that
\[
 Z=(3+K)a-2E_X(1)+R_X-KG(1+r)\ge3L,\qquad
 Z'=Z-M_X\ge Kr+L. \tag{G}
\]
Fix a high row $Y_r$ attaining $G(1+r)$. Write $W_i(z)$ for (C)
with $i$ assigned labels and $E_{Y_r}(1+z)$ in place of $G(1+z)$.
Give the block an even number of labels at score $r$, choosing
\[
 N\ge\max\{2,3L-W_0(0),L+M_X-W_0(0)\}.
\]
For no assigned labels, $z\ge r$ gives $W_0(z)\ge3L$ and
$W_0(z)-M_X\ge L$. For all labels assigned, $z\le r$. The same
bounds hold at $r$ by $1-Kr\ge0$ and at zero by construction.
They hold in between by concavity for the fixed high row.
At a pivot $z=r$, $1\le i<N$, so even after reservation
$W_i(r)-M_X\ge Kr+L+i(1-Kr)\ge1+L$.
This establishes the full counting claim for such groups.

One useful case is
\[
 2G(1)+K(r+G(1+r))\le(3+K)a .\tag{N}
\]
Use a unit minimizer for $X$ and take $L=0$. Since $R_X\ge M_X$,
(G) holds. Also $J_x\ge Kr$ at every test by clipping.

\section{Uniform price bounds for ordinary and tail blocks}\label{sec:uniform}

\subsection{The sharp lower endpoint for ordinary blocks}
We return to $R=x/(1-x)$ and $\lambda=1+R$.
The tail of an ordinary block can be treated exactly by counting
the coordinates above the test price. This gives a sharp threshold
for using one price on every ordinary block.

\begin{proposition}\label{prop:ordinary}
Put
\[
 B_j=\frac{U[(n+3)j-3(n+1)]}{nj(j-U)},\qquad
 j_*=\begin{cases}4&4\le n\le14,\\5&n\ge15,\end{cases}
 \qquad \theta=\frac{B_{j_*}}{1+B_{j_*}} .
\]
For $0<x\le2/3$, every ordinary block has $J_x\ge0$ if and
only if $x\ge\theta$. At $x=\theta$, among ordinary blocks
with $a>0$ and $u>\theta$, equality occurs exactly for
\[
 u=U/j_*,\qquad a=U-u,\qquad e=0,\qquad
 Q=(2+a-u,u^{(j_*)},0,\ldots,0). \tag{OT}
\]
Here $P=(1+a,1+a,0,\ldots)$ as in the ordinary form.
\end{proposition}

\begin{proof}
First $\max_{2\le j\le n+1} B_j=B_{j_*}$, uniquely.
The sign of $B_{j+1}-B_j$ is the sign of
\[
 D_j=3(n+1)(2j+1-U)-(n+3)j(j+1).
\]
The sequence $D_j$ decreases strictly for integer $j\ge2$,
since $D_{j+1}-D_j=6(n+1)-2(n+3)(j+1)<0$.
We have $D_3>0$ (check $n=4$ directly and use $U<3/2$ for
$n\ge5$), $D_5<0$, and
$(2n+3)D_4=5n^2-63n-108$. This gives the stated change at $n=15$.

We shall use
\[
 U/(n+1)<\theta<1/3,\qquad \theta<U/j_* .
\]
For the first inequality compare $B_4$ with $U/(n+1-U)$.
After cancellation the difference has the sign of
$(n-3)^2+3(n-3)U>0$. For the second, $U<3/2$ and $n\ge4$
give $B_4,B_5<1/2$. For the last compare $B_{j_*}$ with
$U/(j_*-U)$, using $j_*<n+1$.

For $a<h$ use $P$ throughout. Then
$J_x\ge(1/C-4)a+e-\lambda(e-x)_+\ge0$, strictly if $a>0$.
For $a\ge h$ put $S=a+u$. At $U$ the smaller excess is
$2(a-h)-(S-U)_+$. Use $Q$ at $x$ and one to get
\[
 J_x\ge3(u-a/n)+K(S-U)_++e-\lambda\sum_{i>1}(Q_i-x)_+ .\tag{O}
\]
The right side is nondecreasing in $x$, as each normalized tail
loss is nonincreasing. We prove that it is nonnegative at
$x=\theta$. When $u\le x$ this follows from $a+e\le nu$.

Suppose $u>x$. Let $j$ count the tails strictly above $x$.
The sum of their excesses is at most $\min(ju,S+e)-jx$.
After inserting this bound the expression in (O), viewed as
a function of $S$, is strictly decreasing up to $U$ and strictly
increasing thereafter. The slopes on the right are at least
$K-3/n-\lambda=2-\lambda>0$. Allowing $S=U$ and writing
$A_1=3(1+1/n)$ thus gives
\[
 J_x\ge A_1u-3U/n+e-\lambda[\min(ju,U+e)-jx].\tag{OC}
\]
For fixed $u$ the minimum over $0\le e\le u$ is attained at
$e=\min(u,(ju-U)_+)$. The two slopes are $1-\lambda<0$ and $1$.
This minimizes over a superset of the feasible values.
The resulting function is piecewise affine in $u$ on $[x,1]$.
Its possible breakpoints are $U/j$ and $U/(j-1)$ when defined
and in the interval. For $j=0,1$ the function is increasing, so
only $u=x$ is needed. For $j\ge2$ the checks are as follows.
\begin{itemize}
\item At $u=x$ the value is at least $A_1x-3U/n>0$.
At $u=1$ we have $A_1-3U/n=3-3h/n$. The value is
$3-3h/n-U$ for $j=2$ and
$3-3h/n-U+R(j-1-U)$ for $j\ge3$. Both are strictly positive
since $n\ge4$, $h<1/2$ and $U<3/2$.
\item At $u=U/j$ the minimizing $e$ is zero. The value equals
\[
 A_1U/j-3U/n-U+R(j-U)=(j-U)(R-B_j)\ge0 .
\]
It vanishes only for $j=j_*$.
\item At $u=U/(j-1)\le1$ we have $j\ge3$ and $e=u$.
The value equals the preceding breakpoint value with $j-1$
in place of $j$, plus $R(1-u)>0$.
\end{itemize}
This proves the assertion for $x\ge\theta$ by persistence of (O).
For equality at $\theta$ with $a>0$, $u>\theta$, the strict slopes
and the unique zero force $S=U$, $u=U/j_*$ and $e=0$.
The active tails must have total mass $j_*u=U$ under cap $u$,
which forces (OT).

Conversely take (OT). Both rows have mass $2+2a$, the parameter
is $a$, and both unit excesses exceed $a$. At $0<x\le\theta$
the row $Q$ realizes $G(x)$ and $G(1)$, and the rows tie at $U$.
Thus $J_x=(j_*-U)(R-B_{j_*})$, giving equality and strict
negativity below the endpoint, as claimed.
\end{proof}

For later use we record a coarser bound for $a\ge h$ and
$0<x\le\min(u,1/2)$. In (O) bound the sum by $(S+e)(1-x/u)$.
The resulting coefficient of $e$ is nonnegative. The minimum in
$S$ occurs at $U$ since $2\ge\lambda$, giving
\[
 J_x\ge3(1+1/n)u-3U/n-\lambda U(1-x/u)
 \ge2\sqrt{3(1+1/n)UR}-U(3/n+1+R). \tag{O'}
\]

\subsection{A common interval for the remaining estimates}
Use the following lower endpoints for the price tests.
\[
\begin{array}{c|cccc}
 n&4&5&6&n\ge7\\\hline
 x_0&195/659&63/233&35/139&1/3\\
 R_0=x_0/(1-x_0)&195/464&63/170&35/104&1/2
\end{array}
\]
\begin{lemma}\label{lem:range}
Ordinary and tail blocks have $J_x\ge0$ for $x_0\le x\le1/2$.
Ordinary and large tail blocks retain this bound through $2/3$.
For a small tail block this bound holds whenever
$x_0\le x\le2/3$ and $x<u$. For a small tail block with $u\le x\le2/3$ one has
\[
 J_x\ge 1-\lambda(x-u)+(2\lambda-2+3/n)a+
 B_0-(3-\lambda)g,\quad
 B_0=b-1,\quad g=G(1)-3a\le\frac{aB_0}{1+a}. \tag{F}
\]
In particular if $u\le2/3$, at $x=u$ such a block contributes at least one.
\end{lemma}
\begin{proof}
For $n=4,5,6$, $x_0=\theta$. For $n\ge7$, $x_0>\theta$.
Thus Proposition~\ref{prop:ordinary} settles the ordinary case.
For a tail block set $s=1-u$. At $0\le z\le a$ the head caps give
\[
 G(1+z)\le 2(a-z)+
 \min\{b(a-z)/(1+a),s-a+z\} .\tag{H}
\]
Indeed $P$ has excess at most $w(a-z)/(1+a)$ and only the head
of $Q$ can contribute. For $z\ge a$, $P$ has zero excess.
For a small block $G(U)=0$, and (F) follows by using $Q$ at $x$
and the bound from $P$ at one. As $a<h<1/2$, $g\le B_0/3$,
so $u\le x\le1/2$ gives nonnegativity.

For a large block with $u\le x$, use $Q$ at both low prices.
Then $J_x\ge W_2(h)$, where
\[
 W_i(z)=w-4+Ka+3u-KG(1+z)+i(1-Kz).
\]
For any $z\le a$ with $z\ge0$, maximize the minimum in (H)
over $a-z$ at the intersection of its two lines. This gives
\[
 W_2(z)\ge3(u-a/n)+b\left(1-\frac{K(1-u)}{1+a+b}\right)\ge u .\tag{W}
\]
For the second inequality the bracket is nonnegative by
$K(1-1/n)\le2+1/n<2+h$. If $a\ge3/n$ the bracket is at least
$u$. Otherwise $3(u-a/n)\ge u$ follows from $nu\ge a+1$
and $a<3/n<2$.

Suppose next $u>x$. At $x$ use $Q$ and bound each tail excess by
the mass of that coordinate times $1-x/u$. Evaluate the resulting
upper bound at the head cap $1+a+s$, since increasing the head
at fixed mass increases this bound. Using the same cap at one gives
\[
 J_x\ge (1+K)a-2s+Rs(1+(a+b)/u)-KG(U). \tag{QT}
\]
For small blocks we can add $(2-R)(s-(1+b)a)_+$ to the right
side, by also using $G(1)\le(2+b)a$ from $P$.
Thus, writing $y=1+b$, minimization at $a=0$ or $s/y$ gives
\[
 J_x\ge s\big[-2+Ry+\min(2-R,(1+K)/y)\big]\ge0.
\]
Indeed $y\ge2$ and $R(1+K)\ge1$ for $R\ge R_0$.

For large blocks write $v=a-h\ge0$. By (H),
$G(U)\le v+\min((1+b/U)v,s)$. In (QT) use $R_0$ in place of $R$.
It suffices to check $v=0$ and $v=sU/(U+b)$, since the resulting
piecewise affine function increases beyond the second point.
At zero the bound is at least $U-2s+2R_0s>0$.
At the second point the terms depending on $b$ are
\[
 s\left((1+R_0s/u)\frac{U}{U+b}+\frac{R_0b}{u}\right).
\]
Their derivative is nonnegative since $U/(U+b)^2\le1/4$
and $u+R_0s\le1\le4R_0$. Set $b=1$ and $V=U/(U+1)$.
Retaining the term in $s^2$ at the second point gives
\[
 J_x\ge U-(K+2-V)s+R_0s(1+U/u)+R_0Vs^2/u .
\]
For a lower bound, replace $K,U,V,R_0$ by $k_0,U_0,V_0,r_0$
respectively in this expression, using the upper bound on $K$
and lower bounds on the other three quantities in the table below.
Put $D_0=k_0+2-V_0-r_0+r_0V_0$ and $B=r_0(U_0+V_0)$.
Since $s=1-u$, the resulting lower bound is
\[
 U_0-D_0-B+D_0u+B/u\ge U_0-D_0-B+2\sqrt{D_0 B}>0 .
\]
The last column verifies the strict inequality.
\[
\begin{array}{c|cccc|c}
 n&k_0&U_0&V_0&r_0&4D_0B-(D_0+B-U_0)^2\\\hline
 4&11/4&4/3&4/7&2/5&7999/19600\\
 \ge5&13/5&11/8&4/7&1/3&17951/176400
\end{array}
\]
This proves the lemma.
\end{proof}

\subsection{Counting the tail blocks}
Give each tail block two labels at score $a$. When $u\le2/3$ use
$Q$ with its head designated and tails optional. Then $\rho(f)=f$
on the tails, and (C) gives at least $W_i(z)$ before reservation.
Deleting one guaranteed term costs at most $u$.
For a large block use (W) for two assigned labels, and
$W_0(z)\ge-1+(2+K)a+3u\ge u$ for zero, since then $z\ge a$.
A pivot has $W_1(a)\ge2a+3u\ge2h+3/n\ge1$.
For a small block with $1/2\le u\le2/3$ the corresponding last
two bounds are $-1+3u\ge u$ and $3u\ge1$. For any small block
with two assigned labels the first bound of (H) gives
\[
 W_2(z)\ge3(u-a/n)+b(1-Ka/(1+a))\ge u
\]
by $Ka<1$ and $nu\ge a+1$.

Call $u>2/3$ coarse. Again use $Q$ with optional tails, including
any unit tails. As $\rho(f)\ge2sf/u$ for $f\le u$, after a
reservation the remaining tail mass is at least $a+b$ and (C)
gives at least
\[
 (1+K)a-2s+2s(a+b)/u-KG(1+z)+i(1-Kz).
\]
This is nonnegative for zero labels and at least one at a pivot,
using $G(1+z)=0$ when $z\ge a$. For two labels use
$G(1+z)\le a+s-z$ and $z\le\min(a,1)$ to get
\[
 2+a+2sa/u-K(s+\min(a,1))
 \ge\min\{2-K/3,3-K-(K-2)/3\}\ge0. \tag{B}
\]
The minimum over $a$ occurs at zero or one. The last inequality
uses $K\le11/4$. Thus the only tail blocks still needing special
treatment are small blocks of scale $u<1/2$, called fine blocks.
\section{Adjacent witnesses and normalization}

For this section only, denote the original block parameter by $A$,
reserving $a$ for a normalized parameter. Here $t$ will be a count
divided by a prefix length. We show that every adjacent block either
triggers one of two common price tests, or satisfies (G) with a
loss $L\ge0$ and
\[
 J_x\ge-L\quad(0<x\le1/2),\qquad
 J_x\ge0\quad(x_0\le x\le2/3).\tag{E}
\]
When applying (G) or (N), use the original parameter $A$.

It remains to handle a block for which the second-prefix alternative
fails. Take one minimizing witness per prefix. Let $j$ be the last
index whose own witness has entry $j$ above one. The second witness has second entry above one, so $j\ge2$
and $j<d$ (otherwise its excess would be $w-d\le A$).
Use the witnesses $X,Y$ at $j,j+1$. Use the normalized variables
\[
 c=1/j,\quad a=A/j,\quad b=w/j-1-a,\quad
 p=X_j-1,\quad u=Y_{j+1}=1-s .
\]
Thus $0<c\le1/2$, $a\ge p>0$, $b>0$ and
\[
 b\le c+((n+1)c-1)u,\qquad (K-2)(b-c)\le 3u/2. \tag{J1}
\]
The first follows from the last $d-j-1$ entries of $Y$.
Put $m_0=G(1)/j-a>0$, $H=G(U)/j-a$, $J=J_x/j$.
Using $Y$ at one gives $m_0\le s$, since the first $j+1$
entries lose at least $1+ju$ under clipping and later entries
have no excess. In particular $s>0$.
If $t$ is the number of entries of $X$ after $j$ above one,
divided by $j$, then $t$ is a positive multiple of $c$ and
\[
 m_0\le\min(tp,b-t). \tag{J2}
\]
This uses the cap on $F_j(X)$ and the total mass, which give
$E_X(1)\le A+jtp$ and $E_X(1)\le w-j(1+t)$.
In particular $b>c$ and (J1) gives $u>0$.

At $x\ge u$, the first $j+1$ positions of $Y$ lose at least
$x+ju$ under clipping, since its head exceeds one. At $x\le u$,
they lose $(j+1)x$, and later positions lose at least the fraction
$x/u$ of their mass, which totals at least $j(b-c)$.
Consequently, with $R=x/(1-x)$,
\[
 J\ge a-KH-(3-\lambda)m_0+
 \begin{cases}
 1+b-c-\lambda s,&x\ge u,\\
 R(b-c)s/u,&x\le u .
 \end{cases} \tag{J3}
\]
At equality either formula works. Clipping a unit minimizer gives
the additional bound $J\ge a-KH-2m_0$ at every test, since
$G(x)\le (1-x)w+xG(1)$.

\subsection{Small crossing height}
Suppose $p<h$.
At $1+p$ only the first $j$ entries of $X$ can contribute,
giving $G(1+p)/j\le a-p$. Write $F=a+Kp$.
If $2m_0\le F-cKp$ use (N) with $r=p$ and $L=0$.
Otherwise $2tp\ge 2m_0>[1+K(1-c)]p$, so $jt>3j/2-1$.
Since $jt$ is integral,
$t\ge3/2-c/2$ (for even $j$ one has $t\ge3/2$).
In particular $t-c\ge1$, $t-3c\ge0$ and $F\ge3m_0/t$.

If $s\ge1/2$, (J3) gives $J_{1/3}/j\ge c$.
Indeed for $s\le2/3$ it gives at least
$F-m_0+(t-c)/2$ and for $s\ge2/3$ at least
$F-m_0/2+t-c-1/2$. Both suffice for $t\le3$ by $F\ge3m_0/t$.
For $t>3$ use $m_0\le2/3$ in the first range and $m_0\le1$
in the second.

Suppose $s<1/2$. We verify (G) with the low row $Y$, $r=p$ and
$L/j=(2m_0-F)_+$. Unit clipping proves the loss bound in (E).
At $x_0$ we have $x_0<u$ and $R_0\ge1/3$. Formula (J3) gives
\[
 J_{x_0}/j\ge F-(2-R_0)m_0+R_0(t-c)s
 \ge (2\sqrt{3R_0}-2+R_0(1-c))m_0\ge0.
\]
For $Z$ the low-price
calculation at $2/3$ gives
\[
 Z/j\ge F+
 \begin{cases}
  2(b-c)s/u,&s\le1/3,\\
  1+b-c-3s,&s\ge1/3 .
 \end{cases}
\]
For the reserved version $Z'=Z-\max_i\rho(Y_i)$ the first
bound loses at most $2cs$. Among the first $j+1$ entries each
correction is at most $2s$. For clarity, if $u\ge2/3$, the first $j+1$
coordinates contribute at least $-2F_{j+1}(Y)+2(j+1)\ge-2A$
to $w-3E_Y(2/3)$. On later entries the estimate used
only $\rho(f)\ge 2sf/u$, and one can delete that lower bound
for a single entry at cost at most $2s$.
In the second bound one may simply lose $2c/3\le2cs$.
Since $t-c\ge1$ and $s\le1/2$ these imply
\[
 Z/j\ge F+(t-c)s,\qquad Z'/j\ge F+(t-3c)s .
\]
For $s\ge1/3$ the first comparison here uses
$1+(t-c)(1-s)-3s\ge 2-4s\ge0$.
Thus $Z\ge3L$. For positive loss use
$4F+(t-c)s\ge(12/t+t-c)m_0\ge6m_0$.
Likewise $Z'\ge Kp+L$, using $F\ge cKp$ and
\[
 2F-cKp+(t-3c)s\ge(5/t+t-3c)m_0\ge2m_0 .
\]
Finally $J_{2/3}\ge Z$. To interpolate take the same low row
$Y$ at both endpoints, keeping $G(1),G(U)$ fixed. The lower
bound with $E_Y(x)$ instead of $G(x)$, multiplied by $1-x$,
is concave in $x$. Both endpoint estimates used this row.

This gives the second bound of (E). Here $Z$ is measured per original
block, whereas $F$ and $m_0$ are measured per unit of $j$.

\subsection{Large crossing height and a thin tail}
Suppose $p\ge h$ and $s\ge2/3$.
Put $F=a-KH$ and $\delta=K-2$. We prove $J_{1/3}/j\ge c$.
By (J3) it suffices to show
\[
 F+b+1.5u\ge 0.5+2c+1.5m_0. \tag{J4}
\]
Let $\ell$ be the number of entries of $X$ after $j$ strictly above
$U$, divided by $j$, and put $v=H+h$.
Since the first $j$ entries of $X$ are at least $U$,
\[
 F\ge p+1-Kv,\quad v\le\ell(p-h),\quad b\ge\ell U+v .
\]
For the last bound $X$ contains
$j(1+\ell)$ entries at or above $U$ and their total mass is at
least $j(1+\ell)U+G(U)$. We retain the sign of $v$ in
this inequality.
Using $Y$ at $U$ gives $H\le s-ch$. If its head exceeds $U$
the first $j+1$ entries lose at least $U+ju$ under clipping,
and otherwise use $a\ge h$. Hence $v\le s+(1-c)h\le1.5$.

If $v\le0$ (in particular if $\ell=0$) then $F\ge p+1$. By (J2) it suffices that
$0.5+p+t-2c\ge0.5m_0$. For $t\ge2c$ use $m_0\le1$, and
for $t=c$ use $m_0\le cp$.

Otherwise $v>0$ implies $\ell\ge c$. By (J1) we have
$1.5u\ge\delta(b-c)\ge\delta(v+\ell h)$ and therefore
\[
 F+b+1.5u\ge 1+p-2v+b+\delta\ell h. \tag{J5}
\]
For $0<\ell\le1/2$, $p-2v\ge h$, and
$h+\delta\ell h\ge\ell$ since $\delta h=1-2h$.
Use $b\ge t+m_0$ and $\ell+t\ge2c$ to obtain (J4).

For $\ell\ge1$ insert $p\ge h+v/\ell$ and $b\ge\ell U+v$
in (J5). This gives at least
\[
 1.5(1+\ell)+(\ell-1)(0.5-h)+(1/\ell-1)v\ge3
\]
by $v\le1.5$ and $\ell+1/\ell\ge2$.
Finally suppose $1/2<\ell<1$. Here $h+\delta\ell h\ge1/2$
and $b\ge\ell+\max(v,m_0)$ by $t\ge\ell$. Thus (J5) is at least
\[
 1.5+\ell+(1/\ell-2)v+\max(v,m_0)
 \ge1.5+\ell+(1/\ell-1)m_0 .
\]
The last expression minus the right side of (J4) is decreasing
in $m_0\le1$. At one it is nonnegative precisely when
$\ell+1/\ell\ge1.5+2c$. This holds for $j\ge4$. For $j=3$
the only possibility is $\ell=2/3$, giving equality. For $j=2$
there is no such $\ell$. This completes (J4).

\subsection{Large crossing height and a thick tail}
Suppose $p\ge h$ and $s<2/3$. We prove
\[
 J_{1/3}/j\ge0,\qquad J_{1/2}/j\ge c .\tag{J6}
\]
Write $F=a-KH$ as before. Put $d_0=(Kp-1)/(1+p)\ge0$.
The mass beyond the first $j$ positions of $X$ is at least $jb$,
each tail entry is at most $1+p$, and so at $U$ the clipped
mass is at least $jU+jbU/(1+p)$. Combining this with the previous
bound from $Y$ gives
\[
 F\ge p+\max\{1-d_0 b,\ c-Ks\}. \tag{J7}
\]

For the two tests take $R=1/2,1$, respectively, and put
$r=\min(1,Rs/(1-s))$. By (J3),
\[
 J\ge F-(2-R)m_0+r(b-c)-e,\qquad
 e=((1+R)s-1)_+ .\tag{J8}
\]
For $x\le u$ the coefficient of $b-c$ in (J3) is $Rs/(1-s)$.
For $x>u$ it is one and the remaining term is $1-(1+R)s$.
The positive part occurs only at the second test for $s>1/2$.

\paragraph{Nonnegative slope.}
If $d_0\le r$, use the first bound in (J7) and $b\ge c+m_0$.
We have $p-d_0\ge2\sqrt{1+K}-(1+K)>1/10$ by the arithmetic
and geometric means and $K\le11/4$. At the first price,
\[
 J\ge p+1-cd_0-1.5s\ge1/10 .
\]
At the second, $J\ge p+1-cd_0+(r-d_0-1)m_0-e$.
If $s\le1/2$ this is at least $1.1-s\ge0.6$ since $r\ge d_0$.
If $s\ge1/2$ it is at least
$2.1-2s+(1-c-s)d_0\ge 2.1-4/3-1/6=0.6$.

\paragraph{Negative slope.}
Suppose $d_0>r$. Replace $m_0$ by $s$ in (J8). As a function of
$b$ the maximum of the two resulting affine lower bounds is minimized
at their intersection. Allowing $b$ to vary freely only lowers
that minimum. The intersection is
\[
 b_*=(1+U/(p-h))B_*,\qquad B_*=s+h(1-c).
\]
Now $p-h>0$. Using $p-h+rUB_* /(p-h)\ge2\sqrt{rUB_*}$ gives
\[
 J\ge c+h-(K+2-R)s+r(B_*-c)+2\sqrt{rUB_*}-e.\tag{J9}
\]
This bound cannot increase if we replace $h,U$ by $\alpha=4/11$,
$V=15/11$ and $K$ by $11/4$. At $R=1$ and $s\ge1/2$ the result
is bounded below by
\[
 1+\tfrac32\alpha-\tfrac{19}4s+2\sqrt{V(s+\alpha/2)}>1/2.
\]
Indeed this concave expression exceeds $1/2$ at both $1/2$ and
$2/3$ by squaring.

It remains to consider $r=Rs/(1-s)$ and $e=0$.
For $R=1/2$ the bound is concave in $c$ and we need only check
$0,1/2$. For $R=1$ subtract the target $c$ and use the worst
value $c=1/2$. Set $D_1=\alpha(1-c)$.
The estimate
\[
 \frac{s+D_1}{s(1-s)}
 =\frac{D_1}{s}+\frac{1+D_1}{1-s}
 \ge(\sqrt{D_1}+\sqrt{1+D_1})^2
\]
replaces the radical in (J9) by a linear lower bound $g s$.
The table uses $g\le2\sqrt{RV}(\sqrt{D_1}+\sqrt{1+D_1})$.
For target $y$ put $A_0=c+\alpha-y$, $B_0=19/4-R-g$.
Multiplying the residual lower bound by $1-s$ gives
\[
 A_0-[A_0+B_0-R(D_1-c)]s+(B_0+R)s^2 .
\]
Its leading coefficient is positive, and its discriminant is negative
in all three cases.
\[
\begin{array}{cccc|r}
 R&c&y&g&\text{discriminant}\\\hline
 1/2&0&0&29/10&-16671/48400\\
 1/2&1/2&0&62/25&-6427/151250\\
 1&1/2&1/2&7/2&-1839/1936
\end{array}
\]
For a direct check of the radical bounds, the respective values of
$4D_1(1+D_1)-(g^2/(4RV)-1-2D_1)^2$ are
$1292999/9000000$, $5687711/87890625$, and $4679/57600$.
This proves (J6) with rational arithmetic alone.

\subsection{Order of the two tests}
At $1/3$ all blocks are nonnegative by Lemma~\ref{lem:range},
(E) and the preceding cases. A bound $J_{1/3}/j\ge c$ gives
$J_{1/3}\ge jc=1$ and finishes the proof by (CP).
If no such case occurs, the only adjacent blocks still needing
classification have large height and a thick tail. They contribute
at least one at $1/2$ by (J6). All other remaining blocks are
nonnegative there by (E) and Lemma~\ref{lem:range}. Thus either
(CP) finishes the proof or all adjacent blocks satisfy (G) and (E).
The tests are successive sufficient conditions. We have not required
blocks already disposed of at the first price to pass the second.

\section{Completion in dimensions six through eight}\label{sec:middle}
Return to the original block parameter $a$ and $t=n/(n+1)$.
After the two tests, if there are no fine blocks, the counting
conditions of Section~\ref{sec:count} hold. In fact all tail groups
then have the ordinary zero and unit guarantees proved after
Lemma~\ref{lem:range}, and the adjacent groups satisfy (G).

Suppose there is a fine block. Define
\[
 H(x)=\frac{1+1/n-2x}{1-x},\qquad
 Y=\frac{1/n+q}{1+q},\qquad H(Y)=T .
\]

At $u\le x\le1/2$, (F) and $nu\ge1$ give every small tail block
at least $H(x)$. In the three dimensions in question $x_0=\theta$
and the following intervals are nonempty.
\[
\begin{array}{c|ccc}
 d&6&7&8\\\hline
 \theta&195/659&63/233&35/139\\
 Y&37/100&14/45&79/294
\end{array}
\]
Take any $\xi\in[\theta,Y]$ and use the common price
\[
 x=\max\bigl(\{\xi\}\cup\{u_i:i\text{ is a fine block}\}\bigr).\tag{M}
\]
All blocks are nonnegative by Lemma~\ref{lem:range} and (E),
since $\theta\le x\le1/2$. If a fine block attains the maximum,
it contributes at least one by (F). Otherwise any fine block
contributes at least $H(\xi)\ge H(Y)=T$ because $H$ decreases.
In either case (CP) proves the lower bound in these three dimensions.

\subsection{Exact range of the price rule}
The restriction on the dimension in this argument is intrinsic
to the rule (M). We formulate this separately from the main bound.
\begin{proposition}\label{prop:floor}
Fix $n\ge4$ and $0<\xi\le1/2$. Consider all finite mixtures of
ordinary and tail blocks with at least one fine block.
The bound $\sum_i J_x^{(i)}\ge T$ at the single price (M) holds
for every such mixture exactly when $4\le n\le6$ and
$\theta\le\xi\le Y$. The same statement holds if fixed entries
and adjacent blocks satisfying (E) may also be included.
\end{proposition}
\begin{proof}
Sufficiency was just proved. To obtain a necessary upper endpoint
take a single fine block with rows
\[
 P_\varepsilon=((1+\varepsilon)^{(3)},0,\ldots,0),\qquad
 Q_\varepsilon=(2+\varepsilon-u,u^{(n+1)}),\qquad
 u=(1+2\varepsilon)/n .
\]
For sufficiently small $\varepsilon>0$, the mass is
$3+3\varepsilon$, the parameter is $\varepsilon$ by the first
two prefixes, and $b=1+\varepsilon$. Both rows have strict unit
excess above the parameter, $u<1/2$, $G(1)=3\varepsilon$ and
$G(U)=0$. If $\xi>Y>1/n$ then $x=\xi$ for small $\varepsilon$.
At $x$ the smaller excess is $2+\varepsilon-u-x$ because
$1+2\varepsilon+u-2x>0$. Consequently
$J_x\to H(\xi)<T$. Thus $\xi\le Y$ is necessary.

If $\xi<\theta$, choose the same fine block so small that
$u<\theta$, possible since $1/n<U/(n+1)<\theta$.
Adjoin copies of (OT). None changes (M), and each contributes
a strictly negative amount by Proposition~\ref{prop:ordinary}.
Finitely many copies suffice to violate the proposed price bound.
This proves the necessity of $\xi\ge\theta$.

Finally, for $n\ge7$,
\[
 Y=\frac{2n^2+n+1}{n(n+1)^2}<\frac{B_4}{1+B_4}\le\theta .
\]
Indeed the numerator of $(4-U)(Y/(1-Y)-B_4)$ over the denominator
$4n(2n+3)(n^3-1)$ is
\[
 -3n^5+10n^4+65n^3+59n^2+66n+27 .
\]
It equals $-736$ at seven and, after division by $n^4$, decreases
strictly on the positive axis. In dimension nine the endpoints
are $Y=53/224$ and $\theta=24/101$. The ordinary block (OT)
has $J_Y=-92/20349$.
\end{proof}
This obstruction concerns only (M) as a stand-alone test.
It does not rule out checking other prices first, incorporating
ordinary scales in the choice of price, or using the group count.

\paragraph{A two-block example at the first excluded dimension.}
For $d=9$, take one copy of (OT) with $u=6/17$, $a=18/17$,
and one copy of the fine block above with $\varepsilon=1/1000$.
At $\xi=Y$ the price in (M) is $Y$, and the sum is
\[
 -\frac{92}{20349}+\frac{10529}{11970}
 =\frac{25439}{29070}=T-\frac{61}{29070}.
\]
At $x=1/3$ the same two blocks give $58/119+251/350>1$.
Thus (CP) still certifies the desired bound on this example.

\section{Several tail scales in higher dimensions}\label{sec:scales}
Assume for the rest of the proof that $n\ge7$, so $K\le17/7$.
Suppose for contradiction that $D/C<T$. There is a fine block,
and all adjacent blocks satisfy (G) and (E). In particular they are
nonnegative throughout $[1/3,2/3]$.

\subsection{Excluding intermediate scales}
Suppose there is a tail scale in $(1/2,2/3]$, and let $v$ be
the largest such scale. We show that
$\sum(J_{1/3}+J_v)\ge2$, contradicting (CP).
Use $L=J_{1/3}$, $H=J_v$ locally and $\lambda=1/(1-v)$.
Consider first a small tail block of scale $u\le v$.
Put $B_0=b-1$ and $g=G(1)-3a$. The head cap on $P$ and the row $Q$
give
\[
 G(U)=0,\qquad g\le\min\{aB_0/(1+a),1-u-2a\}.
\]
Using $Q$ at $v$ gives
\[
 H\ge 1-\lambda(v-u)+(2\lambda-2)a+B_0-(3-\lambda)g. 
\]
All bounds below discard the nonnegative $3a/n$.
If $u\le1/3$, the same estimate at $1/3$ gives
$L\ge1/2+a+B_0/2$. Using unit clipping with $P$ gives
$H\ge5a-2wa/(1+a)\ge-a-2aB_0/(1+a)$.
For $a\le1/4$ this proves $L+H\ge1/2$.
For $a>1/4$, (F) gives $H\ge0$ since
$2-\lambda+(2\lambda-2)a\ge0$ for $2\le\lambda\le3$.

If $u>1/3$, we show
\[
 L+H\ge 1/2+1-\lambda(v-u).
\]
The last term $1-\lambda(v-u)$ is nonnegative and equals one at $u=v$.
If at most two tails of $Q$ exceed $1/3$, its low excess is at most
$2+a-u-1/3+2(u-1/3)$. Thus
$L\ge 3(1-u)/2+a+B_0-3g/2\ge1/2$ and (F) suffices.
Otherwise its excess is at most $w-4/3$, giving
$L\ge1/2-a/2-B_0/2-3g/2$.
It suffices that
\[
 (2\lambda-5/2)a+B_0/2\ge(9/2-\lambda)g .
\]
For $a\le1/4$ use $g\le B_0/5$. Otherwise
$g\le B_0/3$ and $g\le2/3-2a<1/6$, so
$(9/2-\lambda)g-B_0/2\le1/6$ (negative $g$ is immediate).
This proves the assertion. Every such small block pays at least $1/2$
and a maximizing small block pays at least $3/2$.

All coarse blocks are nonnegative at both prices by the $x<u$
part of Lemma~\ref{lem:range}. Ordinary, fixed and large blocks
are nonnegative as well. If a large tail block attains $v$, then
at $x=v=u$ its contribution is at least $W_2(h)$.
For $a\le U-u$ the first inequality of (W) and
$K/(2+h)\le289/287<1.01$ give
\[
 W_2(h)\ge3u-3(U-u)/n+b(u-0.01)>3/2,
\]
using $u>1/2$, $U-u\le1$ and $n\ge7$.
For $a>U-u$ use $G(U)\le a+1-u-h$ to get
$W_2(h)\ge3u-3(U-u)/n+b+2(a-U+u)>3/2$.
Thus a maximizing block and a distinct fine block together suffice.

\subsection{Bounds at a block's own scale}
We record the comparisons needed below for $Y\le x\le1/2$.
A large noncoarse tail block has $J_x\ge0$ at $x\ge u$ by (W).
At $x=u\ge Y$ it gives at least $T-H(u)$.
Indeed with $A_*=\min(a,U)$, (W) for $a\le U$ and the preceding
head bound for $a>U$ give $J_u\ge3u-3A_*/n$.
Since $u\le1/2$,
\[
 3u-3A_*/n-(T-H(u))
 \ge u-3A_*/n+1/[n(1-u)]+q\ge0 .
\]
For the last step use $nu\ge1+A_*$, $2A_*-1\le2$, and
$1/(1-u)+nq\ge1/(1-1/n)+nq\ge2$.

Give an ordinary block with $a\ge h$ scale $\min(u,3/8)$.
At and above this scale it contributes nonnegatively, and at
the scale itself, if at least $Y$, it covers $T-H(x)$.
For $u<3/8$ use (O) for nonnegativity and (O') at $x=u$
by continuity. There $3(1+1/n)x-3U/n$ is nonnegative at $Y$
since $Y\ge3/(2n)$, and its slope exceeds
$(1-1/n)/(1-x)^2\le64/25$, the slope of $T-H(x)$.
For $u\ge3/8$ use the middle bound of (O') at $x=3/8$ to get
\[
 3u+9/(10u)-12/5-27/(8n)
 \ge2\sqrt{27/10}-12/5-27/(8n)
 >3/5-8/(5n)\ge T-H(3/8).
\]
This uses $U\le3/2$ in the combined negative term and $u\ge3/8$.
The bound persists by (O). Small ordinary blocks and fixed entries
are nonnegative throughout.

\subsection{Isolating the fine block}
All noncoarse tail scales are now at most $1/2$. Take the maximum
of $1/3$ and these scales. If it is attained by a tail block,
a small maximizer gives one, or a large maximizer gives $T-H(x)$
and a fine block gives $H(x)$. The remaining terms are nonnegative
by Lemma~\ref{lem:range} and (E). Thus every noncoarse tail scale
is strictly below $1/3$. At $x=1/3$ a fine block satisfies
\[
 J_{1/3}\ge1/2+3u/2+(1+3/n)a+B_0-3g/2
 \ge (w-2)/2+3u/2+3a/n
\]
by (F). Two such blocks suffice. Hence exactly one remains.
Denote its parameter by $A$, its scale by $u_f$, and its mass by
$3+2A+B_f<4$, $B_f\ge0$.

\subsection{The necessary loss}
Take the maximum $x$ of $Y$, all noncoarse (A)
scales, and $\min(u,3/8)$ for ordinary blocks with $a\ge h$.
Thus $Y\le x\le1/2$. At the fine block,
\[
 g=G(1)-3A\le\min(0,B_f-A).
\]
Indeed at most three entries of $P$ exceed one. With three use
both the head cap and the mass bound, and with at most two use
$E_P(1)\le2A$. As $G(1+h)=0$, the estimate from $Q$ gives
\[
 J_x\ge1-\lambda(x-u_f)+(2\lambda-2+3/n)A+
 B_f-(3-\lambda)g\ge1-\lambda(x-u_f)+A .
\]
Here $3-\lambda\ge1$. Since $nu_f\ge1$, this is at least
$H(x)+A$ for $H(x)=(1+1/n-2x)/(1-x)$.
At $x=u_f$ it pays $1+A$, and $H(Y)=T$.
Otherwise a maximizing ordinary or large noncoarse block pays
$T-H(x)$ and all remaining noncoarse terms are nonnegative by
the scale estimates. Thus the total for tail blocks of scale at most $1/2$, ordinary blocks and fixed entries is at least $T+A$.
For each coarse block put $s=1-u$, $0\le s<1/3$. For $a\ge h$
set $L=0$. Indeed the cap estimate (QT), using $r=x/(1-x)\ge3/(2n)$, gives
\[
 J_x\ge(1+K)a-2s+rs(1+(a+b)/u)-K(a+s-h)
 \ge h+1-(2+K-3/n)/3=h-1/3>0.
\]
Here $Y\ge3/(2n)$ by substitution.
For $a<h$ set $L=[2G(1)-(3+K)a]_+$. Then $G(1+h)=0$,
and $G(x)\le xG(1)+(1-x)w$ by using a unit-price minimizer
and clipping each entry. Thus $J_x\ge-L$ in all cases. Include also the losses of all adjacent blocks from (E). Since $D/C<T$, we obtain

\[
 \sum_{\rm coarse}L+\sum_{\rm adjacent}L>A . \tag{L}
\]
This argument allows the coarse set to be empty. The adjacent groups
need not remain nonnegative at the smaller adaptive price.

\section{Converting a loss into counting credit}
Use the coarse low row $Q$ with optional tails. Let $R$ denote
the sum of their $\rho$ values, $R'$ the sum after deleting at
most one term. Since $Q_1\le1+a+s$, tail mass is at least
$a+b+u\ge1+u$ and remaining mass at least one.
Thus $R'\ge3s$. With at least two remaining tails above $2/3$
we get $4s$, with one we get $2s$ and at least $1-u=s$ from
the others, and with none the full remaining mass counts.
Also $R\ge5s$. Indeed with zero, one, two or at least three
tails above $2/3$ the respective bounds are $2-s,2s+1,4s+s,6s$.
Define
\[
 Z=(1+K)a-2s+R,\qquad Z'=(1+K)a-2s+R'.
\]
\begin{lemma}
For every coarse block $Z\ge3L$, $Z'\ge L$ and $Z-Ka\ge L$.
\end{lemma}
\begin{proof}
The bounds on $R,R'$ settle $L=0$. Suppose $L>0$. Then $a<h$ and
$L\le 2s-(1+K)a$ by $Q$, so $a<2s/3$.
If $w<5$, $P$ gives $G(1)\le4a$, hence $L\le3a$.
Together these imply $L\le s$. Now $Z\ge3s+(1+K)a$,
$Z'\ge s+(1+K)a$ suffice.
If $w\ge5$, the tail mass is at least $4-a-s$, and
$\rho(f)\ge2sf/u$. Therefore $R\ge8s$ since $a\le3s$.
After a deletion the remaining mass is at least $3-a\ge2u$,
so $R'\ge4s$. Use $L\le2s$.
\end{proof}

\subsection{The final comparison}
Use the groups of Section~\ref{sec:count}, with (G) for all adjacent
blocks. Every tail block has two labels at its parameter.
At each coarse block, zero assigned labels
give at least $Z'$ with a reservation and $Z$ without one, since $z\ge a$.
A coarse pivot has $z=a$, no reservation and gives at least
$1+Z-Ka\ge1+L$.
For two assigned labels the reserved estimate from (B) is
\[
 2+a+2sa/u-K(s+\min(a,1))\ge
 \min(2-K/3,3-K-(K-2)/3).
\]
This is at least $(3-K)h$ for $2\le K\le17/7$. For the second term multiply by $3K$ to get
$14K-4K^2-9\ge0$ by concavity and the endpoint values. The first term is at least one.
If $z=A$ at a fine pivot, the stronger estimate using $R'\ge3s$
and $G(1+A)\le a+s-A$ is
\[
 2+a+s-K(s+A)\ge2-(K-1)(s+A)>3/5
\]
since $a\ge A$, $A<h\le1/2$.

For the unique fine block, two assigned labels give a nonnegative
contribution from $Q$ even after reservation. For zero labels take
$P$, designating entries at least one and treating all others as
optional. Since $w<4$ there are at most three entries above one,
so $E_P(1)\le3A$. Also $G(1+z)=0$ for $z\ge A$. Formula (C)
therefore gives at least $-(3-K)A$ even with a reservation.
If a coarse group is fully assigned, it covers this amount by (B)
and the preceding comparison. Otherwise every coarse or adjacent
group pays at least its loss after any required reservation and
after allowing one unit for its own pivot if present. By (L)
these payments suffice since $3-K\le1$.

Finally suppose the fine block pivots at $z=A$. Use $l=1/3$.
For each of $P,Q$ evaluate the low selection separately. The
global term $(c-k)(1-3l)$ vanishes for both selections. Thus no
optional term needs to be reserved, even if changing the row
changes more than one selected position. Formula (C) for $P$
and $W_1(A)$ for $Q$ give respectively at least
\[
 1-3A,\qquad 2A+B_f+3u_f .
\]
The shortfall from one is at most
$\min(3A,(1-2A)_+)\le3/5$. Any fully assigned coarse group
covers it by the stronger bound at a fine pivot. Otherwise all
coarse groups are unassigned and each pays at least $3L$.
The adjacent groups pay at least $3L$ whether fully assigned
or unassigned, by Section~\ref{sec:lift}. The sum exceeds $3A$
by (L). This verifies the counting conditions in every case,
contradicting $D/C<T$ and completing Theorem~\ref{thm:exact}.
\hfill$\square$

\clearpage
\section{The normalized shortfall}
\begin{corollary}
For fixed $d=n+2\ge3$ and $m\to\infty$,
\[
 C-\Delta_{2m+1}(d)=\frac{\gamma_d}{m}+O_d(m^{-2}),\qquad
 \gamma_d=\frac{n(n+1)(n^2+1)}{(5n+3)^2(n^2+n+1)} .
\]
In particular $\gamma_3=1/48$, $\gamma_4=30/1183$,
$\gamma_5=10/351$, and $\lim_{d\to\infty}\gamma_d=1/25$.
\end{corollary}
\begin{proof}
Section 15 gives $m\eps_m=b_m/(3+2t)+O_d(1/m)$ independently
of the exact evaluation. Substitute Theorem~\ref{thm:exact}
and divide by $m$. The limit follows by comparing leading terms.
\end{proof}
The fixed-price construction consists of a rank-three instance
and paired additions. The lower bound shows that no finite
collection of independent blocks improves its defect.
It does not classify all minimizing collections, and the
finite-rank normalized optimum remains a separate question.

\paragraph{Use of artificial intelligence.}
Hu Junkai directed the research and selected the questions to pursue.
OpenAI Codex was used extensively to develop mathematical arguments,
search for counterexamples, check calculations, review the literature,
and draft and revise the manuscript. AI systems generated most of
the text. Computational checks were exploratory. The paper does not
claim an end-to-end formal verification.

\end{document}